\documentclass[11pt]{article}

\usepackage{graphicx}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin = 1.28in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,subcaption}
\usepackage{booktabs,float}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{tabularx}
\newcolumntype{C}{>{\centering\arraybackslash}X}
\usepackage{tikz}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{defn}[theorem]{Definition}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\suppfile}[1]{{\small\texttt{\detokenize{#1}}} \cite{MooreResources2026}}
\newcommand{\resources}{\href{https://users.renyi.hu/~kjmoore/unitdistanceresources.html}{companion resources page} \cite{MooreResources2026}}

\title{Unit-distance constructions and small planar maxima}

\author{Kenneth Moore\thanks{R\'enyi Institute, 1053 Budapest, Re\'altanoda u. 13-15, Hungary.
Supported by ERC Advanced Grants 882971 ``GeoScape'' and 101054936 ``ERMiD.''
Email: {\tt moore.kenneth@renyi.hu}.}
}

\date{December 12, 2026}

\begin{document}

\maketitle

\begin{abstract}
We construct point sets with many unit distance pairs in the plane and in three-dimensional space, using a variation of the \emph{diverse beam search} of Engel, Hammond-Lee, Su, Varga and Zs\'amboki. We also give computer-assisted proofs that the planar maxima for $25$, $26$, $27$ and $28$ points are $72$, $76$, $81$ and $85$, respectively. Our computations are also used to independently verify the values found in reports by Artificial Wasteland for $22$, $23$ and $24$ points. These results were created with substantial AI assistance; details of AI use are in a declaration at the end.
\end{abstract}

\section{Introduction}\label{sec:intro}

Given $n$ points in $\RR^2$ or $\RR^3$, how many pairs of point may be one unit apart? For finite set $P\subset\RR^d$, we define its corresponding \emph{unit distance graph} (UDG) to be the graph formed by connecting pairs of points with an edge if they are a distance 1 apart. Write
$$
e(P)=\bigl|\{\{p,q\}\subset P:\lVert p-q\rVert=1\}\bigr|,
\qquad u_d(n)=\max_{P\subset\RR^d,\ |P|=n}e(P),
\qquad u(n)=u_2(n)
$$
for the edge count of the UDG, and the maximal edge counts in dimensions $d$ ond $2$ respectively. It is a very interesting problem to determine the asymptotics of $u(n)$ and $u_3(n)$. We discuss this problem more in the conclusions (Section~\ref{sec:conclusion}), but our focus in this paper is on the exact realizing sets when $n$ is small. The first of our main results is to provide explicit point set constructions for $1\le n\le1{,}000$ in the plane and for $1\le n\le100$ in three dimensions. In both cases, we use a variation of the diverse beam search method of Engel, Hammond-Lee, Su, Varga and Zs\'amboki~\cite{EngelEtAl2025}.

\begin{theorem}\label{thm:planar} 
All of the planar lower bounds in Appendix~\ref{app:plane} hold. For example, we have
$$ u(100) \geq 441 \qquad\text{and}\qquad u(1{,}000)\geq 7{,}755.$$
\end{theorem}

Our first improvement over Engel et al.~\cite[Table~2]{EngelEtAl2025} occurs at $n=99$. Their counts at $99$ and $100$ are $434$ and $439$, and we found sets with $435$ and $441$. Notably, \cite{EngelEtAl2025} also enumerates the maximal sets they found within their searching domain, which is something we did not to peruse.

\begin{figure}[h]
\centering
\ifdefined\tikzpicture
  \let\UDplanarEnd\relax
\else
  \documentclass[tikz,border=4pt]{standalone}
  \def\UDplanarEnd{\end{document}}
  \begin{document}
\fi
\begingroup
\providecommand{\UDshowEdges}{1}
\definecolor{UDplanePoint}{HTML}{4c1130}
\definecolor{UDplaneEdge}{HTML}{c7bac1}
%
% The columns below are i/a/b/c/d, with i the original catalogue
% index (0 to 99). Before rotation the point is exactly
%   Phi(a,b,c,d) = (14a+5c+(42b+33d)sqrt(2), c sqrt(3)+d sqrt(6))/14.
% The two TikZ basis vectors implement a rotation with cosine 2/sqrt(7)
% and sine sqrt(3/7). Each displayed unit segment is 98 pt long.
\begin{tikzpicture}[
  scale=0.642857,
  x={(5.29150262pt,4.58257569pt)},
  y={(-4.58257569pt,5.29150262pt)},
  name prefix=planehundred-,
  ud edge/.style={draw=UDplaneEdge,line width=.36pt,line cap=round},
  ud point/.style={fill=UDplanePoint,draw=white,line width=.65pt}
]
\pgfmathsetmacro{\UDtwo}{sqrt(2)}
\pgfmathsetmacro{\UDthree}{sqrt(3)}
\pgfmathsetmacro{\UDsix}{sqrt(6)}
\foreach \idx/\aaP/\bbP/\ccP/\ddP in {%
   0/-4/ 0/10/ 0,   1/-2/ 0/ 6/ 0,   2/-4/ 3/14/-4,   3/-2/ 0/ 5/ 0,%
   4/ 0/ 4/ 3/-5,   5/-5/ 4/12/-5,   6/-2/ 4/ 5/-5,   7/-4/ 3/ 9/-4,%
   8/-2/ 4/ 4/-5,   9/-4/ 4/ 8/-5,  10/ 0/ 0/ 4/ 0,  11/ 0/ 3/ 1/-4,%
  12/-3/ 0/12/ 0,  13/-5/ 0/13/ 0,  14/-3/ 0/10/ 0,  15/-2/ 0/11/ 0,%
  16/-4/ 0/14/ 0,  17/-4/ 0/13/ 0,  18/-4/ 3/13/-4,  19/-4/ 4/14/-5,%
  20/ 0/ 4/ 1/-5,  21/-3/ 4/ 7/-5,  22/-3/ 3/ 7/-4,  23/-1/ 4/ 3/-5,%
  24/-1/ 3/ 4/-4,  25/-6/ 0/18/ 0,  26/-3/ 3/13/-4,  27/-7/ 4/19/-5,%
  28/-1/ 4/ 6/-5,  29/-3/ 4/ 9/-5,  30/-5/ 4/14/-5,  31/-3/ 4/10/-5,%
  32/-3/ 4/ 8/-5,  33/-1/ 4/ 1/-5,  34/-3/ 3/11/-4,  35/-2/ 4/ 8/-5,%
  36/-5/ 4/13/-5,  37/-1/ 0/ 2/ 0,  38/-1/ 0/ 7/ 0,  39/-3/ 0/ 6/ 0,%
  40/-4/ 4/11/-5,  41/-2/ 4/10/-5,  42/ 1/ 0/-1/ 0,  43/-3/ 4/11/-5,%
  44/-4/ 0/11/ 0,  45/-5/ 0/11/ 0,  46/-1/ 0/ 4/ 0,  47/-2/ 4/ 7/-5,%
  48/-3/ 0/ 9/ 0,  49/-6/ 4/19/-5,  50/-3/ 0/ 7/ 0,  51/-3/ 0/11/ 0,%
  52/-4/ 4/12/-5,  53/-6/ 0/16/ 0,  54/-4/ 4/13/-5,  55/-2/ 4/ 9/-5,%
  56/-5/ 3/14/-4,  57/-3/ 0/ 8/ 0,  58/-6/ 3/16/-4,  59/-5/ 0/16/ 0,%
  60/-2/ 4/ 6/-5,  61/-2/ 3/ 4/-4,  62/-1/ 4/ 4/-5,  63/-3/ 4/ 6/-5,%
  64/-2/ 3/ 6/-4,  65/-1/ 0/ 5/ 0,  66/-3/ 3/ 9/-4,  67/-4/ 4/10/-5,%
  68/-5/ 4/15/-5,  69/-6/ 4/15/-5,  70/-2/ 0/ 8/ 0,  71/-2/ 3/ 7/-4,%
  72/-4/ 3/11/-4,  73/-5/ 4/17/-5,  74/-1/ 0/ 3/ 0,  75/-2/ 0/ 9/ 0,%
  76/-4/ 0/12/ 0,  77/-6/ 4/17/-5,  78/-5/ 4/16/-5,  79/-4/ 4/16/-5,%
  80/-2/ 3/ 9/-4,  81/ 0/ 0/ 2/ 0,  82/-4/ 3/12/-4,  83/-4/ 0/15/ 0,%
  84/-1/ 3/ 6/-4,  85/-2/ 0/ 7/ 0,  86/-1/ 4/ 5/-5,  87/-1/ 0/ 6/ 0,%
  88/-5/ 0/14/ 0,  89/-5/ 3/16/-4,  90/-2/ 3/ 8/-4,  91/-5/ 0/15/ 0,%
  92/-3/ 4/12/-5,  93/-3/ 3/ 8/-4,  94/-7/ 0/18/ 0,  95/ 1/ 4/-2/-5,%
  96/-4/ 0/ 9/ 0,  97/-5/ 3/11/-4,  98/-6/ 4/14/-5,  99/-6/ 0/13/ 0%
}{%
  \coordinate (P\idx) at
    ({14*\aaP+5*\ccP+(42*\bbP+33*\ddP)*\UDtwo},
     {\ccP*\UDthree+\ddP*\UDsix});
}
%
% Each edge i/j occurs once. For a difference (a,b,c,d) put
% A=14a+5c, B=42b+33d. The exact tests for a unit pair are
% A^2+2B^2+3c^2+6d^2=196 and AB+3cd=0.
\ifnum\UDshowEdges=1\relax
  \draw[ud edge] \foreach \ii/\jj in {%
    0/14,0/37,0/40,0/74,0/85,0/91,0/93,0/94,0/99,1/6,1/13,1/17,%
    1/24,1/39,1/42,1/47,1/51,1/87,1/88,1/93,1/96,2/12,2/43,2/56,%
    2/59,2/66,2/71,2/73,2/84,3/8,3/13,3/14,3/22,3/60,3/65,3/76,%
    3/81,4/10,4/23,4/31,4/41,4/43,4/60,4/81,4/84,4/95,5/6,5/7,%
    5/8,5/13,5/27,5/29,5/45,5/52,5/77,6/9,6/31,6/36,6/52,6/86,%
    6/93,6/95,7/45,7/50,7/56,7/58,7/63,7/64,7/66,8/20,8/22,8/29,%
    8/40,8/62,9/32,9/33,9/36,9/69,9/96,9/97,10/12,10/15,10/42,10/46,%
    10/51,10/84,10/85,11/42,11/61,11/62,11/66,11/74,11/84,11/90,11/93,11/95,%
    12/43,12/65,12/76,12/85,12/91,13/14,13/17,13/25,13/30,13/39,13/72,13/99,%
    14/25,14/29,14/38,14/43,14/74,14/81,14/82,14/83,14/90,15/16,15/26,15/41,%
    15/51,15/87,16/38,16/48,16/54,16/85,16/87,16/88,16/89,17/19,17/34,17/52,%
    17/53,17/57,17/65,17/87,18/26,18/31,18/51,18/58,18/64,18/78,18/84,18/91,%
    18/93,19/28,19/29,19/30,19/34,19/47,19/77,19/83,20/24,20/28,20/29,20/32,%
    20/33,20/35,20/81,21/30,21/39,21/47,21/52,21/57,21/61,21/62,21/69,21/98,%
    22/24,22/56,22/67,22/71,22/82,22/96,23/31,23/35,23/37,23/40,23/46,23/63,%
    23/64,23/67,24/34,24/47,24/61,24/72,24/80,24/81,24/82,25/44,25/49,25/51,%
    25/77,25/83,25/89,25/94,26/41,26/79,26/83,26/84,26/89,26/90,27/40,27/49,%
    27/52,27/58,27/78,27/94,27/98,28/29,28/38,28/54,28/60,28/65,28/80,29/55,%
    29/57,29/64,29/77,29/78,29/82,30/43,30/47,30/49,30/60,30/72,30/91,30/98,%
    31/36,31/41,31/48,31/51,31/67,31/71,31/73,31/77,32/33,32/35,32/48,32/50,%
    32/54,32/68,32/69,32/72,32/86,33/37,33/60,33/61,33/95,34/35,34/56,34/64,%
    34/72,34/75,35/40,35/68,35/75,35/78,35/85,36/54,36/58,36/60,36/63,36/88,%
    37/42,37/48,37/61,37/81,37/85,37/96,38/80,38/81,38/83,38/85,39/44,39/61,%
    39/74,39/99,40/43,40/56,40/62,40/63,40/76,40/78,40/93,40/98,41/54,41/73,%
    41/75,41/86,42/85,42/87,42/95,43/49,43/60,43/62,43/79,43/90,44/45,44/46,%
    44/51,44/52,44/59,44/66,44/67,44/70,44/74,44/94,45/53,45/57,45/94,46/50,%
    46/51,46/64,46/75,46/76,46/86,47/67,47/68,47/70,47/92,48/53,48/59,48/71,%
    48/72,48/75,48/81,48/87,48/96,49/52,49/79,49/89,49/92,50/63,50/76,50/85,%
    50/88,51/80,51/88,51/92,52/55,52/62,52/66,52/69,52/73,52/86,52/92,53/56,%
    53/57,53/59,53/69,53/77,53/96,54/60,54/76,54/86,54/89,55/62,55/70,55/73,%
    55/78,55/79,55/84,56/64,56/71,56/76,56/77,57/64,57/65,57/70,57/91,58/66,%
    58/88,58/89,58/93,58/94,58/97,59/68,59/70,59/73,59/75,60/63,60/66,60/85,%
    60/95,61/66,61/72,61/97,62/65,62/71,62/74,63/98,64/84,65/71,65/76,66/80,%
    66/84,66/85,66/89,67/68,67/77,67/96,68/69,68/82,68/88,68/92,70/74,70/83,%
    70/84,70/91,72/89,72/90,72/97,73/77,75/76,75/81,78/79,78/91,79/83,80/82,%
    80/89,80/92,82/88,83/91,85/88,85/91,86/87,86/90,86/92,86/95,87/90,88/96,%
    89/90,90/93,91/94,93/97,94/99,96/97,97/98,97/99,98/99%
  }{(P\ii) -- (P\jj)};
\fi
\foreach \idx in {0,...,99}{%
  \filldraw[ud point] (P\idx) circle[radius=3.1111pt];
}
\end{tikzpicture}%
\endgroup%
\UDplanarEnd%
\caption{A set of $100$ points in the plane determining $441$ unit distances.}
\label{fig:planar100}
\end{figure}

\begin{theorem}\label{thm:spatial}
All of the spatial lower bounds in Appendix~\ref{app:space} hold. For example, we have 
$$ u_3(52)\geq 282 \qquad\text{and}\qquad u_3(100)\geq 728. $$
\end{theorem}

The $52$ point spatial constructions interestingly consists of two congruent sets of $26$ points. Each of them determines $96$ unit pairs, and a further $90$ join the two sets, resulting in $282$ unit pairs total.

\begin{figure}[H]
\centering
\ifdefined\tikzpicture
  \let\UDfinishFigure\relax
\else
  \documentclass[tikz,border=4pt]{standalone}
  \def\UDfinishFigure{\end{document}}
  \begin{document}
\fi
\begingroup
\providecommand{\UDshowInternal}{1}
\providecommand{\UDshowLinks}{1}
\definecolor{UDblue}{HTML}{3f528d}
\definecolor{UDorange}{HTML}{8d3f45}
\definecolor{UDgrey}{HTML}{414A5B}

% Orthographic projection along (30,11,27). The two screen axes are
% (-5,-6,8)/sqrt(125) and (2,-3,-1)/sqrt(14), at 55 pt per coordinate.
\begin{tikzpicture}[
  scale = 0.93526,
  x={(-24.59675pt, 29.39874pt)},
  y={(-29.51610pt,-44.09810pt)},
  z={( 39.35480pt,-14.69937pt)},
  line cap=round,
  name prefix=udgraph-,
  ud point/.style={draw=white,line width=.70pt},
  ud back/.style={line width=.32pt},
  ud far/.style={line width=.40pt},
  ud mid/.style={line width=.48pt},
  ud near/.style={line width=.57pt},
  ud front/.style={line width=.66pt}
]
% Coordinates are in units of 1/sqrt(6).
% For each A_i=(x,y,z), take B_i=(-y,-x,-z)+(-t,-t,t), t=2/sqrt(3).
% This is a half-turn about the line through (-t,-t,t)/2 parallel to (1,-1,0).
\pgfmathsetmacro{\UDshift}{2/sqrt(3)}
\foreach \i/\xx/\yy/\zz in {%
   1/-2/-1/ 0,   2/-2/ 1/ 0,   3/-1/-1/-1,   4/-1/-1/ 1,%
   5/-1/ 0/-2,   6/-1/ 0/ 0,   7/-1/ 0/ 2,   8/-1/ 1/-1,%
   9/-1/ 1/ 1,  10/ 0/-2/-1,  11/ 0/-2/ 1,  12/ 0/-1/ 0,%
  13/ 0/ 0/-1,  14/ 0/ 0/ 1,  15/ 0/ 1/ 0,  16/ 0/ 2/-1,%
  17/ 0/ 2/ 1,  18/ 1/-1/-1,  19/ 1/-1/ 1,  20/ 1/ 0/-2,%
  21/ 1/ 0/ 0,  22/ 1/ 0/ 2,  23/ 1/ 1/-1,  24/ 1/ 1/ 1,%
  25/ 2/-1/ 0,  26/ 2/ 1/ 0%
}{%
  \coordinate (A\i) at (\xx,\yy,\zz);
  \coordinate (B\i) at ({-\yy-\UDshift},{-\xx-\UDshift},{-\zz+\UDshift});
}

% Edge lists use i/j for a segment from the first class's point i
% to the second class's point j. Draw from back to front by midpoint depth.
\def\UDedges#1#2#3#4{%
  \draw[#3] \foreach \i/\j in {#4}{(#1\i) -- (#2\j)};
}

% Depth 1 of 5
\ifnum\UDshowLinks=1\relax
  \UDedges{A}{B}{ud back,draw=UDgrey!23}{%
    1/26,2/17,3/17,5/9,5/22,6/17,10/24}
\fi
\ifnum\UDshowInternal=1\relax
  \UDedges{A}{A}{ud back,draw=UDblue!23}{%
    1/5,2/5,5/10}
  \UDedges{B}{B}{ud back,draw=UDorange!23}{%
    7/17,7/24,9/22,16/24,17/22,17/23,17/26,22/26}
\fi

% Depth 2 of 5
\ifnum\UDshowLinks=1\relax
  \UDedges{A}{B}{ud far,draw=UDgrey!32}{%
    1/16,1/23,2/8,2/15,3/15,3/21,4/16,4/26,5/14,6/21,%
    6/24,8/2,8/14,10/21,10/25,11/26,12/15,12/24,13/9,13/22,%
    16/7,18/22,20/7}
\fi
\ifnum\UDshowInternal=1\relax
  \UDedges{A}{A}{ud far,draw=UDblue!36}{%
    1/8,1/9,1/10,1/11,1/13,2/3,2/4,2/13,3/11,3/15,%
    3/20,4/10,5/12,5/15,5/16,5/18,5/23,6/10,8/12,8/20,%
    10/20}
  \UDedges{B}{B}{ud far,draw=UDorange!36}{%
    2/7,2/14,2/16,2/17,4/22,6/17,6/24,7/15,7/19,8/17,%
    9/16,9/21,11/22,12/22,12/24,13/24,13/26,14/23,14/26,15/19,%
    15/22,16/21,16/26,17/21,19/26,22/25,24/25}
\fi

% Depth 3 of 5
\ifnum\UDshowLinks=1\relax
  \UDedges{A}{B}{ud mid,draw=UDgrey!41}{%
    4/20,6/8,6/13,7/16,7/23,8/6,9/15,11/23,12/13,12/25,%
    13/6,13/12,13/19,14/15,14/21,15/2,15/9,15/14,16/4,18/12,%
    18/14,20/4,20/11,21/14,21/19,23/7}
\fi
\ifnum\UDshowInternal=1\relax
  \UDedges{A}{A}{ud mid,draw=UDblue!49}{%
    1/7,1/14,2/7,2/14,2/16,2/17,3/14,3/21,4/13,4/15,%
    4/21,6/11,6/16,6/18,6/19,6/23,7/12,8/14,8/17,8/21,%
    9/12,9/13,9/16,10/19,10/21,10/25,11/18,12/20,12/23,15/18,%
    15/20,16/20}
  \UDedges{B}{B}{ud mid,draw=UDorange!49}{%
    1/7,1/9,1/14,2/4,2/13,3/14,3/15,4/13,4/15,4/21,%
    5/15,5/16,6/11,6/16,6/19,6/23,7/11,7/12,8/12,8/14,%
    8/21,9/12,9/13,11/21,11/25,12/23,13/19,13/25,14/18,14/25,%
    15/18,15/20,16/20,18/26,20/26,23/25}
\fi

% Depth 4 of 5
\ifnum\UDshowLinks=1\relax
  \UDedges{A}{B}{ud near,draw=UDgrey!50}{%
    7/20,9/5,9/13,11/20,12/18,14/5,14/8,14/18,15/3,15/12,%
    16/1,17/2,17/6,19/13,19/21,19/25,21/3,21/6,23/1,23/11,%
    24/6,24/12,25/12,25/19,26/4,26/11}
\fi
\ifnum\UDshowInternal=1\relax
  \UDedges{A}{A}{ud near,draw=UDblue!62}{%
    4/22,6/17,6/24,7/11,7/15,7/17,7/19,7/24,9/21,9/22,%
    11/21,11/22,11/25,12/22,12/24,13/19,13/24,13/25,13/26,14/18,%
    14/23,14/25,15/19,16/21,16/24,16/26,17/21,17/23,18/26,20/25,%
    20/26,23/25}
  \UDedges{B}{B}{ud near,draw=UDorange!62}{%
    1/5,1/8,1/11,1/13,2/3,2/5,3/11,3/20,3/21,4/10,%
    5/12,5/18,5/23,6/10,6/18,8/20,10/19,10/21,10/25,11/18,%
    12/20,20/25}
\fi

% Depth 5 of 5
\ifnum\UDshowLinks=1\relax
  \UDedges{A}{B}{ud front,draw=UDgrey!59}{%
    17/3,21/10,22/5,22/13,22/18,24/10,25/10,26/1}
\fi
\ifnum\UDshowInternal=1\relax
  \UDedges{A}{A}{ud front,draw=UDblue!75}{%
    14/26,15/22,17/22,17/26,19/26,22/25,22/26,24/25}
  \UDedges{B}{B}{ud front,draw=UDorange!75}{%
    1/10,5/10,10/20}
\fi

% Vertices are drawn last. A fine white rim separates them from passing edges.
\def\UDpoints#1#2#3#4{%
  \foreach \i in {#4}{%
    \filldraw[ud point,fill=#2] (#1\i) circle[radius=#3pt];
  }%
}
\UDpoints{A}{UDblue!82}{2.10}{1,3,5}
\UDpoints{A}{UDblue!86}{2.40}{2,6,8,10}
\UDpoints{A}{UDblue!91}{2.75}{4,9,11,12,13,16,18,20}
\UDpoints{A}{UDblue!95}{3.10}{7,14,15,19,21,23}
\UDpoints{A}{UDblue!100}{3.40}{17,22,24,25,26}

\UDpoints{B}{UDorange!82}{2.10}{17,22,24,26}
\UDpoints{B}{UDorange!86}{2.40}{7,9,14,15,16,23}
\UDpoints{B}{UDorange!91}{2.75}{2,4,6,8,19,21,25}
\UDpoints{B}{UDorange!95}{3.10}{1,11,12,13,18,20}
\UDpoints{B}{UDorange!100}{3.40}{3,5,10}
\end{tikzpicture}%
\endgroup%
\UDfinishFigure%
\caption{A set of 52 points in $\RR^3$ determining 282 unit distances. Each colour class contributes 96 unit pairs, and the grey segments join the 90 remaining pairs.}
\end{figure}

We next turn to exact values in the plane. Alexeev, Mixon and Parshall~\cite{AMP} determined $u(n)$ exactly for all $n\leq21$. In three recent online reports, Artificial Wasteland~\cite{AW23,AW22,AW24} has claimed the values for $n=22,23,24$. We first verify these three values independently, and then extend the determination of $u(n)$ to $n=28$. 

\begin{theorem}\label{thm:planar22-28}
For $22\le n\le28$, we have
\[
\begin{array}{c|rrr|rrrr}
 n &22&23&24&25&26&27&28\\ \hline
 u(n)&60&64&68&72&76&81&85
\end{array}.
\]
\end{theorem}

The matching constructions for these optimal values were each already known~\cite{AP} (Figure~\ref{fig:2728} shows realizations of the final two). It is notable that optimal bounds can also be proven in dimension 3 with similar methods to ours, though we chose not to focus on this and leave the problem for further projects to pursue (See Remark~\ref{rem:12}).

\begin{figure}[H]
\centering
% Compile directly with pdfLaTeX, or load tikz in the preamble and use
%   \input{planar27_28.tex}
% To use one panel alone, set \def\UDpanel{27} or \def\UDpanel{28}
% locally before the input. To hide all edges, set \def\UDshowEdges{0}.
\ifdefined\tikzpicture
  \let\UDpairEnd\relax
\else
  \documentclass[tikz,border=4pt]{standalone}
  \def\UDpairEnd{\end{document}}
  \begin{document}
\fi
\begingroup
\providecommand{\UDpanel}{0}
\providecommand{\UDshowEdges}{1}
\definecolor{UDplanePoint}{HTML}{4c1130}
\definecolor{UDplaneEdge}{HTML}{c7bac1}
\def\UDpairUnit{63pt}
% In a narrower manuscript column, reduce both panels by the same factor.
\ifx\UDpairEnd\relax
  \ifnum\UDpanel=0\relax
    \ifdim\linewidth<417pt \def\UDpairUnit{.150\linewidth}\fi
  \else
    \ifdim\linewidth<208pt \def\UDpairUnit{.298\linewidth}\fi
  \fi
\fi
\begin{tikzpicture}[
  x=\UDpairUnit,y=\UDpairUnit,
  name prefix=udpair-,
  ud edge/.style={draw=UDplaneEdge,line width=.36pt,line cap=round},
  ud point/.style={fill=UDplanePoint,draw=white,line width=.65pt}
]
% Each row is i/a/b/c/d for the point a+b*w+c*q+d*w*q,
% where w=(1+i*sqrt(3))/2 and q=(5+i*sqrt(11))/6.
% The coordinate expressions below incorporate the rotations and
% translations from the two reference figures.
\pgfmathsetmacro{\UDthree}{sqrt(3)}
\pgfmathsetmacro{\UDeleven}{sqrt(11)}
\pgfmathsetmacro{\UDthirtythree}{sqrt(33)}
\def\UDdrawGraph#1#2#3{%
  \ifnum\UDshowEdges=1\relax
    \draw[ud edge] \foreach \ii/\jj in {#3}{(#1\ii) -- (#1\jj)};
  \fi
  \foreach \idx in {0,...,#2}{%
    \filldraw[ud point] (#1\idx) circle[radius=2pt];
  }%
}
%
% Left panel. Rotate by -arg(q)/2.
\ifnum\UDpanel=28\relax\else
\begin{scope}
  \foreach \idx/\pa/\pb/\pc/\pd in {%
     0/-2/ 2/ 0/-5,   1/-2/ 2/ 0/-6,   2/-3/ 2/ 1/-5,   3/-3/ 2/ 1/-4,%
     4/-1/ 2/ 0/-6,   5/ 0/ 0/ 0/-4,   6/ 0/ 0/-1/-4,   7/-1/ 2/ 1/-6,%
     8/ 0/ 0/-1/-3,   9/-2/ 2/ 1/-6,  10/-1/ 0/-1/-4,  11/-1/ 1/-1/-3,%
    12/-1/ 1/-1/-4,  13/-2/ 1/ 1/-5,  14/-2/ 3/ 1/-6,  15/-1/ 2/ 0/-5,%
    16/-3/ 1/ 1/-5,  17/-3/ 1/ 1/-4,  18/-3/ 1/ 2/-5,  19/-1/ 0/-1/-3,%
    20/-1/ 1/ 0/-4,  21/-2/ 3/ 0/-5,  22/-3/ 2/ 2/-5,  23/-2/ 1/ 1/-4,%
    24/-1/ 0/ 0/-4,  25/-2/ 1/ 2/-5,  26/-2/ 3/ 0/-6%
  }{%
    \coordinate (A\idx) at
      ({((2*\pa+\pb+2*\pc+\pd)*\UDthirtythree+3*(\pb-\pd))/12+1.37228132},
       {((-2*\pa-\pb+2*\pc+\pd)*\UDthree+3*(\pb+\pd)*\UDeleven)/12+2.77614373});
  }
  \UDdrawGraph{A}{26}{%
    0/1,0/9,0/15,0/17,0/19,0/21,1/4,1/9,1/10,1/16,%
    1/26,2/3,2/12,2/13,2/16,2/22,2/26,3/11,3/17,3/21,%
    3/22,3/23,4/6,4/7,4/13,4/15,4/26,5/6,5/7,5/8,%
    5/20,5/24,5/25,6/8,6/10,6/12,6/13,7/9,7/14,7/15,%
    7/25,8/11,8/15,8/19,8/23,9/14,9/18,9/24,10/12,10/16,%
    10/19,10/24,11/12,11/19,11/20,11/21,12/20,12/26,13/16,13/23,%
    13/25,14/20,14/21,14/22,14/26,15/21,15/23,16/17,16/18,17/18,%
    17/19,17/23,18/22,18/24,18/25,19/24,20/22,20/24,21/26,22/25,%
    23/25}
\end{scope}
\fi
%
% Right panel. Rotate by pi/6.
\ifnum\UDpanel=27\relax\else
\begin{scope}[shift={(3.44444444,0)}]
  \foreach \idx/\pa/\pb/\pc/\pd in {%
     0/ 0/ 0/ 0/ 0,   1/-1/ 1/-1/ 0,   2/-1/ 0/ 0/-1,   3/ 0/ 0/ 0/-1,%
     4/ 1/-1/ 0/ 0,   5/-1/ 0/-1/ 0,   6/ 0/-1/-1/ 0,   7/-1/ 1/ 0/-1,%
     8/ 0/-1/ 0/ 0,   9/ 1/-1/ 0/-1,  10/-1/ 0/ 1/-1,  11/ 0/ 1/ 1/-1,%
    12/ 1/ 0/ 0/-1,  13/ 1/ 0/ 0/ 0,  14/ 0/ 1/ 0/ 0,  15/ 0/ 1/ 0/-1,%
    16/ 0/ 1/-1/ 0,  17/-1/ 0/ 0/ 0,  18/-1/ 1/ 0/ 0,  19/ 1/-1/-1/ 0,%
    20/ 0/ 0/-1/ 0,  21/ 0/ 0/ 1/-1,  22/ 0/-1/ 0/-1,  23/-1/ 1/ 1/-1,%
    24/ 1/ 0/-1/ 0,  25/ 1/ 0/ 1/-1,  26/ 1/-1/ 1/-1,  27/ 0/-1/ 1/-1%
  }{%
    \coordinate (B\idx) at
      ({((6*\pa+5*\pc)*\UDthree-(\pc+2*\pd+1)*\UDeleven)/12},
       {(6*\pa+12*\pb+(5+\UDthirtythree)*\pc+10*\pd+5)/12});
  }
  \UDdrawGraph{B}{27}{%
    0/3,0/4,0/8,0/13,0/14,0/17,0/18,0/20,0/21,1/5,%
    1/7,1/16,1/18,1/20,2/3,2/5,2/7,2/10,2/17,2/22,%
    3/7,3/9,3/12,3/15,3/20,3/21,3/22,4/8,4/9,4/13,%
    4/19,4/26,5/6,5/17,5/20,6/8,6/19,6/20,6/22,7/15,%
    7/18,7/23,8/17,8/22,8/27,9/12,9/19,9/22,9/26,10/17,%
    10/19,10/21,10/23,10/27,11/14,11/15,11/21,11/23,11/25,12/13,%
    12/15,12/24,12/25,13/14,13/24,13/25,14/15,14/16,14/18,15/16,%
    16/20,16/24,17/18,18/23,19/20,19/24,20/24,21/23,21/25,21/26,%
    21/27,22/27,23/24,25/26,26/27}
\end{scope}
\fi
\end{tikzpicture}%
\endgroup%
\UDpairEnd%
\caption{Constructions showing $u(27)= 81$ and $u(28)= 85$. The first graph is the only known extremal graph up to isomorphism, where the second is not (see also Figure~\ref{fig:witness28}).}
\label{fig:2728}
\end{figure}

Sections~\ref{sec:planar}--\ref{sec:optimality} give the proofs of our three theorems, in order. The \resources{} contains all coordinates for the point sets, verification programs, and certificates. The proofs heavily rely on computer algorithms for verification.

\section{Planar constructions}\label{sec:planar}

In this section, we first describe the method of proving Theorem~\ref{thm:planar} through simple integer-arithmetic calculations. We then give a rough overview of the search method. 

The diverse beam search of Engel et al.~\cite{EngelEtAl2025} grows and trims point sets, penalising frequent visits to the same configurations. In our variation, we retain several configurations at each size, exchange points locally, and most crucially, search additional arithmetic modules and translated layers. Our counts for $29\leq n\le98$ agree with those in~\cite[Table~2]{EngelEtAl2025}. The \href{https://users.renyi.hu/~kjmoore/unit-distance-graphs/index.html}{planar viewer} \cite{MooreResources2026} and the Appendix~\ref{app:plane} archive give an example for every $1\leq n\leq 1{,}000$. Above the threshold of $28$ points, we can offer no guarantee of optimality for the constructions.

\begin{defn}[Congruent copies and coordinate fields]
Two point sets in $\RR^d$ are \emph{congruent} if a Euclidean isometry maps one onto the other. A \emph{coordinate field} of $P\subseteq\RR^d$ is a real number field $F$ such that some congruent copy of $P$ lies in $F^d$. If a coordinate field is contained in every coordinate field of $P$, we call it the \emph{smallest coordinate field} of $P$.
\end{defn}

For example, the Moser lattice used by Engel et al.~\cite{EngelEtAl2025} lies in $\QQ(\sqrt3,\sqrt{11})^2$. Our largest constructions have smallest coordinate field $\QQ(\sqrt2,\sqrt3,\sqrt{19})$. The coordinate field is a property of the point set up to congruence, but other realisations of the same abstract graph may have different coordinate fields.

\subsection{Verification of the planar bounds}
\label{sec:lower-certificates}

\begin{proof}[Proof of Theorem~\ref{thm:planar}]
For each $1\le n\le1{,}000$, let $P_n$ be the set of $n$ points given in the planar archive. For every unordered pair of points we express the squared distance in a fixed basis of the coordinate field over $\QQ$, and derive checks for unit-length that use only integer arithmetic, so that a computer can verify the constructions easily. The first comparison checks that the points are distinct, and the second counts the unit pairs.

We first illustrate the tests by assuming that $n\in [99,...\, ,675]$ so that $P_n$ lies in the rank-four module $\Phi(\ZZ^4)$, where we define
\begin{equation}\label{eq:lower-module}
\Phi(a,b,c,d)= 
\left(\frac{14a+5c+(42b+33d)\sqrt2}{14},
\frac{c\sqrt3+d\sqrt6}{14}\right)
\in \QQ(\sqrt2,\sqrt3)^2.
\end{equation}
For a difference vector between two points of this form $\Phi(a,b,c,d)$ and $\Phi(a',b',c',d')$, put  
$$(A,B,C,D)=(14a+5c-14a'-5c',\ \ 42b+33d-42b'-33d',\ \ c-c',\ \ d-d').$$
Expanding the difference's squared length gives
$$
\|\Phi(a,b,c,d)-\Phi(a',b',c',d')\|^2=\frac{A^2+2B^2+3C^2+6D^2+2(AB+3CD)\sqrt2}{196}.
$$
Consequently, we have an exact unit-distance test for pairs of these points: check that 
\begin{equation}\label{eq:lower-unit}
 A^2+2B^2+3C^2+6D^2=196,
 \qquad AB+3CD=0.
\end{equation}
Similar integer checks exist for all $P_n$ in other coordinate fields (for $n\in [1,98]\cup[676,1{,}000]$), therefore all pair counts in the chart can be checked with only integer arithmetic. In all, there are five modules that are used in our constructions, and the derivation of the checks akin to equation~\eqref{eq:lower-unit} for each of them is completed in Appendix~\ref{app:lower-certificates-app}.

The program \suppfile{verify_catalogue.py} on the resources page checks that the integer calculations stay within range and examines all $\sum_{n=1}^{1{,}000}\binom n2=166{,}666{,}500$ pairs. It finds no coincidences, and gives the counts $e(P_n)$ in Appendix~\ref{app:plane}, proving the theorem.
\end{proof}

The coordinates also allow us to check that the field in our largest constructions is necessary. For each $676\le n\le1{,}000$, the resource file \suppfile{verify_fields.py} finds two unit vectors $v,w$ from a common vertex of $P_n$ to two others, with
$$
v\cdot w=\frac{3+9\sqrt2-\sqrt{57}+\sqrt{114}}{28},\qquad
|\det(v,w)|=\sqrt3\,\frac{9-9\sqrt2+\sqrt{57}+3\sqrt{114}}{84}.
$$
Both quantities belong to every coordinate field of $P_n$. The dot product has four distinct conjugates under the independent sign changes of $\sqrt2$ and $\sqrt{57}$, so it generates $\QQ(\sqrt2,\sqrt{57})$. The determinant is then $\sqrt3$ times a nonzero element of $\QQ(\sqrt2,\sqrt{57})$, so every coordinate field also contains $\sqrt3$.

\subsection{Beam search in the plane}\label{sec:lower-search}

To run our search, we first choose a large finite set of candidate points and form their unit distance graph, which we call the \emph{host} graph. Finding a good construction of size $n$ in this host then simply amounts to finding $n$ vertices that induce many edges. One way to obtain a host is to start at the origin of a selected module, and take all points reachable in at most a prescribed number of unit steps. A few words on the number of modules tested is at the start of Appendix~\ref{app:lower-certificates-app}

For $\Phi(\ZZ^4)$, equation~\eqref{eq:lower-unit} bounds all four integer variables $A,B,c,d$. Enumerating the solutions with $A\equiv5c\pmod{14}$ and $B\equiv33d\pmod{42}$ gives $24$ unit steps, compared with $18$ in the Moser lattice~\cite[Theorem~2.5]{EngelEtAl2025}. We ran most of our searches involving the module $\Phi(\ZZ^4)$ within 8 unit steps from the origin (the `radius eight graph ball'), which is a host graph consisting of $82{,}291$ vertices and $836{,}040$ edges.

The \emph{beam} at size $n$ is a small collection of promising $n$-point sets. We retain sets with different edge counts rather than only the ones with the most, since a set with fewer edges may admit better extensions. In the search on $\Phi(\ZZ^4)$, we kept up to $32$ distinct sets at each size.

For a set $P$ of vertices of the host graph $G$, write $d_P(v)=|N_G(v)\cap P|$. Across our searches we used the following moves to generate new candidate sets.
\begin{itemize}
\item \emph{Growth.} We add a point $b\notin P$, favouring large values of $d_P(b)$. This gives a candidate for the next beam.

\item \emph{Trimming.} We delete a point $a\in P$, favouring small values of $d_P(a)$. This gives a candidate for the preceding beam.

\item \emph{Exchange.} We replace $a\in P$ by $b\notin P$. The change in the edge count is
$$ 
d_{P\setminus\{a\}}(b)-d_P(a) = d_P(b)-d_P(a)-\mathbf{1}_{\{a,b\}\in E(G)}.
$$
The last term accounts for the fact that $a$ is no longer present when we add $b$.

\item \emph{Regrowth.} We delete several points from $P$ and grow the remaining set back to its original size. This can improve a set even when no single exchange does.

\item \emph{Recombination.} Given two saved sets $A$ and $B$ in the same host, we can grow $A\cap B$ or trim $A\cup B$ to the desired size. This is powerful as the overlap between two promising sets heuristically could form a very promising core.
\end{itemize}

In some planar searches we also exchanged two points at a time. Throughout, we used simulated annealing, where an exchange that resulted in a loss of $k>0$ edges was accepted with probability $\exp(-k/T)$, with the temperature $T$ decreasing over the course of each round of exchanges.

\subsection{Optimising translated layers}\label{sec:lower-layers}

To find the largest of our constructions, we modified the search by breaking into layers, and optimizing the edges within and between those layers. This was done for two reasons, the first being computational complexity. For comparison, the graph ball of radius eight about the origin contains $82{,}291$ points in $\Phi(\ZZ^4)$. and $1{,}954{,}747$ in the full rank-six module used by the largest constructions. But there is also a heuristic advantage. If all the points chosen so far lie in one layer, the first point in a new field adds at most two edges, so we expect that the optimal sets may contain layers of comparable sizes.

If $P$ and $P+z$ are disjoint and $|z|=1$. Their union gives at least $2e(P)+|P|$ unit pairs, since each point of $P$ is at unit distance from its translate. We are able to increase this slightly, though; if a nonzero vector $u$ occurs frequently as a difference in $P$, then it is worth trying a translation by a unit vector $z$ with a direction chosen so that it satisfies $|z-u|=1$ as well. Then whenever $p,p+u\in P$, the points $p+u$ and $p+z$ give an additional unit pair.

We identified that subsets of $\QQ(\sqrt2,\sqrt3)^2$ have a distance of $\frac{3}{\sqrt{7}}$ occurring very frequently in six evenly spaced directions coming from a particular rotated hexagon. Specifically, identify the plane with $\mathbb C$ and put
$$
\omega=\frac{1+i\sqrt3}{2},\qquad
u=\frac{15+3i\sqrt3}{14},\qquad
z=\frac{u}{2}\left(1+\frac{i\sqrt{19}}3\right).
$$
Then $u=\Phi(0,0,3,0)$, $|u|^2=9/7$ and $|z|=|z-u|=1$. Index the layers by a finite subset of the triangular lattice $\ZZ+\ZZ\omega$. In layer $t\in \ZZ+\ZZ\omega$ we choose a finite set $P_t\subseteq\Phi(\ZZ^4)$ and use the points of $P_t+tz$. These translates are disjoint, since for distinct indices $s,t$ the vector $(t-s)z$ does not belong to $\QQ(\sqrt2,\sqrt3)^2$.

\begin{lemma}\label{lem:layers}
Let $h=t-s$ for two distinct layer indices $s,t$. There are no unit pairs between the two layers unless $|h|=1$, in which case the number of them is
\begin{equation}
\label{eq:translation_count}
|P_s\cap P_t|+\bigl|P_s\cap(P_t+hu)\bigr|.
\end{equation}
\end{lemma}
\begin{proof}
For $p\in P_s$ and $q\in P_t$ put $v=q-p$ and $a=hu$. Then
$$ 
|v+hz|^2
=\left|v+\frac a2\right|^2
+\frac{19}{36}|a|^2
+\frac{\sqrt{19}}{3}\, v\cdot(ia).
$$
The first two terms, and $v\cdot(ia)$, belong to $\QQ(\sqrt2,\sqrt3)$. Since $\sqrt{19}\notin \QQ(\sqrt2,\sqrt3)$, a unit distance requires $v\cdot(ia)=0$. Thus $v$ is parallel to $a$ and $1\ge19|h|^2/28$. As $|h|^2$ is a positive integer, it must equal 1. The remaining equation gives $v=0$ or $v=-a$, and each choice gives a unit pair counting towards one of the two terms in equation~\eqref{eq:translation_count}.
\end{proof}

The lemma is used to optimise several layers at once. For example, we can start with the same set $P$ in the three layers indexed by $0$, $1$, and $\omega$. Writing $N_v(P)=|\{p\in P:p+v\in P\}|$, the edge count is
$$
3e(P)+3|P|+N_u(P)+N_{\omega u}(P)+N_{\omega^2u}(P).
$$
Thus we can run the beam search on a single copy, giving a weight of three to unit pairs and weight one to pairs whose difference is one of $\pm u,\pm\omega u,\pm\omega^2u$. We then allow moves within the union of the layers, so their sizes and shapes can change independently.

The layered search first beat the single-layer search at $n=676$, and did so at every subsequent size in this range. The best sets we found used a triangle for $676\leq n\leq 951$ and a rhombus for $952\leq n\leq 1{,}000$. We tested many variations of this, and considered translates of the modules as well.

\section{Spatial constructions}\label{sec:spatial}

In three dimensions we again search for dense subsets of a finite unit distance host graph. For $1\leq n\leq 100$, we found it worthwhile to change host configurations more often than in the planar search. For example, our search in $\frac{1}{\sqrt{50}}\mathbb Z^3$ matched our best counts at $n=50$ and $n=53$. At $n=51$ and $n=52$, we gained one and two unit pairs, respectively, by taking points from two translates of $\frac{1}{\sqrt6}\ZZ^3$. The \href{https://users.renyi.hu/~kjmoore/unit-distance-graphs-3d/index.html}{spatial viewer} \cite{MooreResources2026} and the Appendix~\ref{app:space} archive give a construction for every $1\leq n\le100$.

\subsection{Verification of the spatial bounds}\label{sec:spatial-certificates}

\begin{proof}[Proof of Theorem~\ref{thm:spatial}]
Let $S_n$ be the set given for $n$ in the spatial archive. As in Section~\ref{sec:lower-certificates}, we check distinctness and count all unit pairs using exact coordinates for the sets. For points of the form $x/\sqrt m$, where $x\in\ZZ^3$ and $m$ is a positive integer, it suffices to test whether $\|x-y\|^2=m$ on the unscaled triples.

Some of our constructions have the following form of quadratic coordinates. Suppose the points are given by
$$
p_i=\frac{U_i+\sqrt d\,V_i}{\sqrt{m+k\sqrt d}}, \qquad U_i,V_i\in\ZZ^3,
$$
where $d>1$ is squarefree, $m,k\in\ZZ$ and $m+k\sqrt d>0$. Writing $u=U_i-U_j$ and $v=V_i-V_j$, we have $\|p_i-p_j\|=1$ precisely when
$$
\|u\|^2+d\|v\|^2=m,\qquad 2u\cdot v=k.
$$
Thus in this case, two integer comparisons suffice to test a pair. These are the only two forms of points needed to check all of the bounds.

The verifier \suppfile{verify.py} reconstructs the coordinates in fields and compares the complete list of unit pairs with the edge list supplied for each $S_n$. This also covers candidates first found by numerical searches. Checking all $\sum_{n=1}^{100}\binom n2=166{,}650$ pairs gives $n$ distinct points in each case and the counts $e(S_n)$ in Appendix~\ref{app:space}. Hence $u_3(n)\ge e(S_n)$ throughout the stated range.
\end{proof}

\begin{remark}\label{rem:12}
We have proved $u_3(12)=35$ separately. The \href{https://users.renyi.hu/~kjmoore/unit-distance-graphs-3d/twelve_points_optimality.pdf}{proof} and the \href{https://users.renyi.hu/~kjmoore/unit-distance-graphs-3d/twelve_points_optimality.zip}{source code and certificate} are available on the author's website \cite{MooreResources2026}. Determining which of the larger spatial constructions are optimal would make an interesting project, but it is something we chose not to focus on here. Independently, van den Berg~\cite{vandenBerg2026} determined $u_3(n)$ for all $n\leq 11$, and subsequently verified our result that $u_3(12)=35$ using a different computational approach.
\end{remark}

\subsection{Beam search in three dimensions}\label{sec:spatial-search}

The beam search of Section~\ref{sec:lower-search} used only the adjacency relation, with a fixed host. The same exchange formulas apply in $\RR^3$ as well; we store promising sets, and make the steps of growth, trimming, exchange, regrowth, and recombination, with simulated annealing.

A major difference is that the geometry of $\RR^3$ has us constructing hosts in different ways, and expecting it to change more frequently. For a positive integer $m$, let $D_m=\{v\in\ZZ^3:\|v\|^2=m\}$. To construct an initial host in $m^{-1/2}\ZZ^3$, we begin with the origin and the points $v/\sqrt m$ for $v\in D_m$. Among the sums $w\in D_m+D_m$ we give preference to those with many ordered representations $w=v+v'$, because each such representation gives a distinct unit neighbour $v/\sqrt m$ of $w/\sqrt m$ in the initial set. 

We also construct hosts from translates of lattices and from copies of planar sets, sitting in parallel planes. For small sets ($n\le 50$) we also generated candidates without imposing any lattice constraints. Given a set $S$ in the beam, we intersect the three unit spheres centred at each noncollinear triple in $S$, which yields at most two points. This procedure finds every point with at least three unit neighbours in $S$, since a sphere meets a line in at most two points. We then evaluate each candidate outside $S$ by counting its unit neighbours in all of $S$.

We also use reflections to construct a host from an already dense set $S$. Reflection in a plane through three noncollinear points of $S$ fixes those points, and preserves all unit pairs in the copy. For each such plane $H$, let $S_H$ be the reflected copy. We discard planes with $S_H=S$ and rank the remaining planes by the score
$$ 
3|S\cap S_H|+\bigl|\{(p,q)\in S\times(S_H\setminus S):\|p-q\|=1\}\bigr|.
$$
The first term rewards overlap, while the second counts the unit pairs joining new points to the original set. We sample two to five planes from the top of this ranking and take the union of $S$ and the corresponding copies. In some runs we also include images of $S$ under compositions of two of the sampled reflections. We then run the beam search on the unit distance graph of the union, with no symmetry constraint on the selected subset.

\section{Planar optimality at orders 22--28}\label{sec:optimality}

We give the main steps of the computer-assisted proof of
Theorem~\ref{thm:planar22-28}. At $28$ points the key is to force $21$
points with $53$ unit pairs. Reconstructing this subset and one more
point leaves just one graph up to isomorphism. It contains a second
configuration that the same argument forbids. The accompanying detailed
proof retains the original subsection numbers for reference.

We prove the upper bounds by (finite) induction, starting with the classification
through $21$ points of Alexeev, Mixon and Parshall~\cite{AMP}. At $22$,
$23$ and $24$ points this gives an independent verification of the results
reported by Artificial Wasteland~\cite{AW22,AW23,AW24}. The matching lower
bounds were known~\cite[Table~1]{AP}. We give exact witnesses in the supplement.

Throughout the proof the graph of a point set contains \emph{every} unit
pair. Its induced subgraphs have the same property. In particular we may
delete vertices freely, whereas deleting a single edge could invalidate
a geometric test that uses a missing edge. We therefore consider every
possible edge count above the claimed maximum.

\subsection{How the search covers every realisation}
Let $G$ have $n$ vertices and $m$ edges. Summing over the single-vertex
deletions, and then considering each deletion separately, gives
\begin{equation}\label{eq:short-delete}
 (n-2)m=\sum_{v\in V(G)}e(G-v)\le n\,u(n-1),
 \qquad \delta(G)\ge m-u(n-1).
\end{equation}
These two inequalities determine the small list of targets below.

To see why the enumeration is exhaustive, follow a hypothetical example
backwards. Delete a minimum-degree vertex, preferring one with the most
neighbours of minimum degree. Record the degree counts at each step.
The program first lists all possible transitions of these counts, then
reverses the process, trying every neighbourhood consistent with each
transition. Ties in the deletion rule are resolved by isomorphism
invariants, with any remaining ties retained. An insertion can be skipped
by symmetry only if a verified automorphism of the smaller graph carries
it to an equivalent choice. Thus, inductively, the reverse search contains
a copy of every realisable target provided that each rejection test is
necessary.

Here is one such test. Two distinct points have at most two common unit
neighbours. If $k,l$ are both common neighbours of $i,j$, the intersections
of the two unit circles are symmetric about the midpoint of their centres.
Writing the points as complex numbers, we obtain
\[
                         z_i+z_j=z_k+z_l.
\]
These equations hold simultaneously, so a collection of four-cycles can
force two vertices to coincide or force a required unit length to be
impossible. Unit triangles give further linear relations after branching
over both orientations. Substitution into the squared-length equations
then gives exact algebraic tests. A graph is discarded only if all
possibilities fail. An inconclusive test retains the case. In particular,
the search makes no restriction on the coordinate field.

The detailed proof accompanying this section gives the degree-count
inequalities, the geometric tests and their justifications, including the
forbidden subgraphs from~\cite{GP2019}. One ten-vertex pattern was drawn
from the Artificial Wasteland catalogue and excluded independently by the
parallelogram identity. We use none of that project's enumeration records.

\subsection{The successive exclusions through 27 points}
For $22$ points, \eqref{eq:short-delete} permits up to $62$ edges. The
five extremal $21$-point graph types in~\cite{AMP} admit no new point
with four unit contacts. This is a finite calculation over the
$5\binom{21}{4}$ choices of contacts. The parallelogram equations first
parametrise the realisations, keeping the relative angle free in the
flexible case. The four required contacts then contradict distinctness
or the distance equations in every case. Deleting a minimum-degree vertex
from a putative example with at least $61$ edges therefore leaves at most
$56$ edges. Since that vertex has degree at most five, only $61$ remains.

We now proceed from left to right in the following table. In each
successive column, applying \eqref{eq:short-delete} to the previous
maximum leaves precisely the indicated edge counts to exclude.
\[
\begin{array}{c|rrrrrr}
 n&22&23&24&25&26&27\\ \hline
 \text{Edges to exclude}&61&65&69&73&78,77&82\\
 u(n)&60&64&68&72&76&81
\end{array}
\]
At $22$ the search leaves five labelled graphs. In each the parallelogram
equations express a vector of length two or three as a sum of fewer unit
vectors. At $23$, $24$ and $25$ there are no survivors. At $26$, a graph
with $78$ edges must be six-regular, since the minimum degree is six and
the degree sum is $156$. Separate searches for $78$ and $77$ edges both
give empty lists.

At $27$, an $82$-edge graph has minimum degree six and total excess
$\sum_v(d(v)-6)=2$. The only branch left by the first enumeration
contains a $3\times3$ rook graph $A=K_3\square K_3$. Its nine vertices
span exactly $18$ edges since $u(9)=18$. An outside vertex has at most
two neighbours in $A$. Indeed, a nonadjacent pair in $A$ already has
two common neighbours, and three pairwise adjacent neighbours would
give a unit $K_4$.

Let $t$ be the excess on $A$ and put $O=G-A$. Counting the cut gives
\[
 e(A,O)=18+t,\qquad e(O)=46-t,\qquad \delta(O)\ge4.
\]
For $t=0,1,2$ the lists covering the possible graphs on $O$ have
respectively $4,9,29$ rows. The first list comes from the extremal
$18$-point graphs in~\cite{AMP}. The other two come from enumerating
$18$-vertex graphs subject to the degree and geometric restrictions.
The key is to compare the descriptions obtained by deleting two different
rooks. If a second rook $B\subset O$ accounts for all the remaining
excess, every $z\in Z=O-B$ has degree six. Hence in $G-B$ the number
of neighbours of $z$ in $A$ must be $6-d_O(z)$. The multiset of pairs
\[
              \bigl(d_Z(z),\,6-d_O(z)\bigr),\qquad z\in Z,
\]
must therefore occur in the opposite list, where the second entry counts
contacts with its distinguished rook.

For $t=0$, each row has a rook containing both excess units, and the
required multiset is absent from the $44$-edge list. For $t=2$, each row
contains a rook of excess zero, already excluded. For $t=1$, the single
remaining excess unit can be placed in $111$ ways across the nine rows.
In $101$ of them a rook avoids it. In the other ten a rook contains it
and the required multiset is absent from the $45$-edge list. This excludes
the final branch and proves $u(27)\le81$.

\subsection{From 81 unit pairs to 85}\label{sec:witness28}
\begin{proposition}\label{prop:witness}
There are $27$ points in the plane determining $81$ unit pairs, and an
additional point at unit distance from four of them. Consequently
$u(27)=81$ and $u(28)\ge85$.
\end{proposition}
\begin{proof}
Identify the plane with $\mathbb C$ and put
\[
 w=\frac{1+i\sqrt3}{2},\qquad q=\frac{5+i\sqrt{11}}6,\qquad
 b=-wq,\qquad c=(1-2w)(1-q).
\]
For $T=\{0,1,w\}$, let $P=T+bT+cT$. Each summand is a unit equilateral
triangle, since $|b|=|c|=1$. To check distinctness, write a typical sum as
\[
 x+by+cz=x+(1-2w)z-\big(wy+(1-2w)z\big)q,
 \qquad x,y,z\in T.
\]
Since $q\notin\QQ(w)$, equality of two sums forces
$|x-x'|=\sqrt3\,|z-z'|$. Each difference has modulus zero or one.
Thus $x=x'$ and $z=z'$, and then $y=y'$. Changing a single summand
gives $3\cdot9\cdot3=81$ unit pairs. This proves $u(27)=81$.

A vanishing coefficient of $q$ similarly forces $y=z=0$, so $1-w\notin P$.
The new point $1-w$ is at unit distance from the four points
\[
 0,\qquad 1,\qquad w+b+c=1-w-q+wq,\qquad w+wb+c=1-w+wq.
\]
Indeed, its distances to the last two are $|q(1-w)|$ and $|wq|$.
Consequently $u(28)\ge85$. The verifier in \suppfile{core/witness/} (component C) checks all $\binom{28}{2}=378$ pairs.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=.97\textwidth]{figs/optimal_27_28.pdf}
\caption{The extremal sets $P=T+bT+cT$ and $P\cup\{1-w\}$, drawn at the same
scale. The new point $1-w$ and its four incident unit segments are shown in red.}
\label{fig:witness28}
\end{figure}

\subsection{The two possible improvements at 28 points}
By \eqref{eq:short-delete}, $26u(28)\le28\cdot81$, so only $87$ and
$86$ edges remain to be excluded. The two contradictions have a common
form. A graph with so many edges would have to contain a dense induced
subgraph, yet this subgraph cannot be extended to the whole graph.
Write $s/m$ for an induced subgraph on $s$ vertices with $m$ edges.

\newpage

\paragraph{The case of 87 edges.}
Here $\delta(G)\ge6$ and the total excess over six is six. The finite
reductions in the detailed proof, \S4.6, give the following two facts.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
\item $G$ is rook-free, has maximum degree at most eight, and contains
at most six points in any unit triangular lattice. Under these restrictions
every $22$ vertices span at most $57$ edges.
\item There are six vertices of degree six spanning at least seven edges.
\end{enumerate}
The first calculation considers possible attachments to a rook, then
to a lattice patch, and finally to the neighbours of a vertex on its unit
circle. For the second, let $F$ consist of the vertices of degree greater
than six and put $k=|F|\le6$. The remaining vertices span $81-6k+e(F)$ edges, by
counting degrees. For $k\le5$, deleting a further $5-k$ of them leaves
at least $51$ edges on $23$ vertices. The calculation searches for a
dense six-vertex subset in these graphs. For $k=6$ it also checks whether
the six vertices of $F$ can be attached to a candidate on $22$ vertices.
Now delete the six vertices in (ii). At least $87-6\cdot6+7=58$ edges
remain, contradicting (i).

\paragraph{The case of 86 edges.}
This time the minimum degree can be five. We need bounds on induced
subgraphs \emph{inside a hypothetical $28/86$}. Write $B(s)$ for such a
bound. It may be smaller than $u(s)$, since the other $28-s$ vertices
must still be accommodated.

\begin{lemma}\label{lem:short-structure}
Suppose that $G$ is a full unit graph of type $28/86$. Then
\[
\begin{array}{c|rrrrrrrrr}
 s&7&15&16&17&18&19&20&21&22\\ \hline
 B(s)&11&32&35&38&42&45&49&53&57 .
\end{array}
\]
There is a $21/53$ in $G$. Every such subgraph has minimum degree
exactly four and none contains an $18/42$.
\end{lemma}

We recall how the computations establish the lemma. The full arguments
appear in Sections~4.7 and~4.8 of the detailed proof. First one excludes rooks and
seven-point intersections with unit triangular lattices, treating both
possible minimum degrees. The resulting bounds on dense subgraphs
force a $21/53$. To illustrate the forcing argument, deleting a vertex of
degree five leaves a $27/81$. In the absence of a $21/53$ the deletion
bounds would make this graph six-regular. A triangular prism in it would
then leave $81-6\cdot6+9=54$ edges on $21$ vertices, which is impossible.
The remaining prism and diamond cases, including minimum degree six in
$G$, are treated in the supplement.

Every $21/53$ extends to a $22/57$. Indeed, the seven remaining vertices
span at most eleven edges, so at least $86-53-11=22$ edges cross the cut.
Some outside vertex has at least four contacts, and $B(22)=57$ permits
at most four. If the $21/53$ contained an $18/42$, its other three
vertices would supply eleven edges, with at most three contacts each
to the $18$ by $B(19)=45$. They must form a path with three contacts
each or a triangle with contact counts $3,3,2$. In either case one can
grow the $18/42$ through a $19/45$ and a $20/49$ to the $21/53$, and
then to a $22/57$. The local enumeration checks these extensions and
shows that none permits the required exterior contacts. This exclusion
is local to a $21/53$.

The smaller bounds are obtained by looking at the complement of a
putative dense set $D$. If $|D|=s$, $e(D)=x$ and $Y=G-D$, let $c(y)$
count the neighbours of $y$ in $D$. Necessarily
\[
 \sum_{y\in Y}c(y)=86-x-e(Y),\qquad
 x+\sum_{y\in S}c(y)+e(S)\le B(s+|S|)\quad(S\subseteq Y).
\]
One can now test a graph on $Y$ and its contact counts before deciding
which vertices of $D$ receive the contacts. Starting with $B(s)=3s-12$
for $13\le s\le17$, the calculation rules out equality first at $16,17$,
then at $15,14,13$. It uses the local exclusion above when a test would
put an $18/42$ inside a $21/53$.

\subsection{Reconstructing the forced subgraph}
Choose a $21/53$ and delete a vertex of degree four. The remaining
$20/49$, denoted by $X$, has minimum degree at least four by $B(19)=45$.
Since its degree sum is $98$, it has at least two vertices of degree four.
No two can be adjacent, since deleting an adjacent pair would leave an
$18/42$ in the chosen $21/53$.

Choose two degree-four vertices $x,y$ with the largest possible number
$\sigma$ of common neighbours of degree five in $X$. Put
$J=X-\{x,y\}$. Then $J$ is an $18/41$, and its vertices of degree three
are exactly those common neighbours. Thus $0\le\sigma\le2$. This gives
three starting points for the reverse search.

\begin{itemize}[leftmargin=1.5em,itemsep=3pt]
\item If $\sigma=2$, the two degree-three vertices cannot be adjacent,
since their deletion would leave a $16/36$. Deleting both gives a
$16/35$. Their remaining neighbourhoods are disjoint because they
already share $x,y$.
\item If $\sigma=1$, deleting the unique degree-three vertex gives a
$17/38$ of minimum degree at least three. If it has a vertex of degree
three, delete one more to reach a $16/35$. Otherwise start at $17/38$.
\item If $\sigma=0$, the pair-selection lemma in \S4.9 of the detailed
proof lets us choose $x,y$ so that $J$ has degree multiset
$4^8 5^{10}$ or $4^9 5^8 6^1$. The argument counts common neighbours
of pairs of higher-degree vertices in $X$. In this case start at $18/41$.
\end{itemize}

In the first two cases any $16/35$ reached has minimum degree at least
three by $B(15)=32$. Starting with the three covering lists, we undo
the deletions, restore $x,y$ as nonadjacent vertices, and then add two
successive vertices with four contacts each. The first recovers the
chosen $21/53$ and the second uses its guaranteed extension to $22/57$.
The enumerations in Section~4.10 of the detailed proof give the following
labelled counts, so the same graph may occur several times.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Starting type & Starting rows & $20/49$ & $21/53$ & $22/57$\\
\midrule
$16/35$ & $19{,}527$ & 28 & 2 & 8\\
$17/38$ & $755$      & 5  & 0 & 0\\
$18/41$ & $5{,}659$  & 4  & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}

All eight survivors are isomorphic. In the representative supplied with
the certificate, deleting vertex $1$ leaves a $21/53$, and deleting
vertices $3,4,5$ as well leaves an $18/42$. Crucially, the $21/53$ here
need not be the one used to generate the candidate. Lemma~\ref{lem:short-structure}
applies to \emph{every} $21/53$, so this is a contradiction. This excludes
$86$ edges and proves $u(28)=85$, completing Theorem~\ref{thm:planar22-28}.

\paragraph{Verification.}
The detailed proof and the \resources{} give the justifications and
the inputs for the finite calculations. Component A covers $22$--$27$
points. Component B contains the $87$-edge exclusion and the initial
reductions for $86$ edges. Component C completes the latter argument.
In particular, \suppfile{core/end/eight.py} checks the eight isomorphisms
and the two deletion counts directly. The quick audit checks the stored
records, witnesses and final contradictions. Repeating the enumerations
requires the separate full replay described in the supplement.

\section{Conclusions} 
\label{sec:conclusion}

This research was partly motivated by the fact that small dense unit distance graphs have played important roles in other areas, such as Euclidean Ramsey theory. One other motivation comes from the beautiful problem of determining the asymptotic behaviour of $u(n)$. For unrestricted planar sets, OpenAI~\cite{OpenAI2026Lower} first proved that $u(n)>n^{1+\delta}$ for an unspecified $\delta>0$ and arbitrarily large $n$. Sawin~\cite{Sawin2026} subsequently provided an explicit constant with $u(n)>n^{1.014}$, and Yu~\cite{Yu2026} reports a Lean proof with $1.048048$ in place of $1.014$. In the other direction, OpenAI~\cite{OpenAI2026Saving} proved that $u(n)=O(n^{4/3-\varepsilon})$ for some absolute $\varepsilon>0$. 

The asymptotics of $u_3(n)$ have been explored as well, with Zahl \cite{Zahl2019} in 2019, and Martini in 2026 \cite{Martini2026} proving bounds of the form $u_3(n)\leq n^{\alpha-\varepsilon}$ with $\alpha=295/197$ and $\alpha=103/69$ respectively. The lower bound currently stands at $u_3(n)>n^{4/3}\log\log n$ for all sufficiently large $n$, which is due to Erd\"os \cite{Erdos1960}.

Although our bounds cannot help to predict with any confidence what the asymptotic will be, we provide a plot of the first $1{,}000$ two-dimensional constructions here. Fitting $\log e(P_n)$ against $\log n$ by least squares, with equal weight on each integer from $400$ to $1{,}000$, gives
$$
  e(P_n)\approx 2.1083\,n^{1.1883}.
$$
The two curves in Figure~\ref{fig:planar-growth} visually coincide. The largest relative error, computed before rounding the coefficients, is about $0.358\%$. Interestingly, it occurs at $n=675$, exactly one point before the layered search first beats the single-layer search in Section~\ref{sec:lower-layers}.

\begin{figure}[htbp]
\centering
\begingroup
\definecolor{atlasbg}{HTML}{FAFCFB}
\definecolor{atlasaxis}{HTML}{7F9285}
\definecolor{atlastick}{HTML}{526158}
\definecolor{atlasgrid}{HTML}{DDE5DF}
\definecolor{atlasdata}{HTML}{183E2A}
\definecolor{atlasfit}{HTML}{B26425}
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[
    x=0.551865bp,y=0.029364706bp,
    every node/.style={inner sep=0pt,font=\sffamily\fontsize{12.5}{14}\selectfont},
    counts/.style={draw=atlasdata,line width=1.8bp,line join=round},
    fitcurve/.style={draw=atlasfit,line width=1.8bp,dash pattern=on 9bp off 5.4bp}]
  \fill[atlasbg] (-122,-1594) rectangle (1052,8950);
  \foreach \y in {2000,4000,6000,8000}
    \draw[atlasgrid,line width=.8bp] (0,\y) -- (1000,\y);
  \draw[atlasaxis,line width=.8bp] (0,8500) -- (0,0) -- (1000,0);
  \foreach \x in {0,200,400,600,800}
    \node[atlastick] at (\x,-425) {\x};
  \node[atlastick] at (1000,-425) {1,000};
  \node[atlastick,anchor=east] at (-14,0) {0};
  \foreach \k in {2,4,6,8}
    \node[atlastick,anchor=east] at (-14,\k000) {\k,000};
  \node at (500,-1170) {Number of points $n$};
  \node[rotate=90] at (-94,4250) {Unit distances};
  % One coordinate (n,b(n)) for every size in Appendix A.
  \draw[counts] plot coordinates {
    (1,0) (2,1) (3,3) (4,5) (5,7) (6,9) (7,12) (8,14)
    (9,18) (10,20) (11,23) (12,27) (13,30) (14,33) (15,37) (16,41)
    (17,43) (18,46) (19,50) (20,54) (21,57) (22,60) (23,64) (24,68)
    (25,72) (26,76) (27,81) (28,85) (29,89) (30,93) (31,97) (32,101)
    (33,105) (34,109) (35,114) (36,119) (37,123) (38,128) (39,132) (40,137)
    (41,141) (42,146) (43,150) (44,155) (45,160) (46,164) (47,169) (48,174)
    (49,180) (50,183) (51,188) (52,192) (53,197) (54,202) (55,206) (56,211)
    (57,216) (58,221) (59,226) (60,231) (61,235) (62,240) (63,246) (64,252)
    (65,256) (66,261) (67,266) (68,271) (69,276) (70,281) (71,286) (72,291)
    (73,296) (74,301) (75,306) (76,312) (77,317) (78,322) (79,327) (80,332)
    (81,338) (82,345) (83,350) (84,355) (85,360) (86,365) (87,370) (88,375)
    (89,380) (90,385) (91,390) (92,396) (93,401) (94,406) (95,412) (96,418)
    (97,423) (98,429) (99,435) (100,441) (101,447) (102,453) (103,459) (104,465)
    (105,472) (106,478) (107,484) (108,490) (109,496) (110,502) (111,508) (112,514)
    (113,521) (114,527) (115,533) (116,539) (117,546) (118,552) (119,558) (120,564)
    (121,571) (122,577) (123,583) (124,590) (125,596) (126,602) (127,608) (128,615)
    (129,621) (130,627) (131,634) (132,640) (133,647) (134,653) (135,660) (136,666)
    (137,672) (138,679) (139,685) (140,692) (141,698) (142,705) (143,711) (144,718)
    (145,724) (146,731) (147,737) (148,744) (149,750) (150,757) (151,763) (152,770)
    (153,777) (154,783) (155,790) (156,797) (157,803) (158,810) (159,817) (160,824)
    (161,830) (162,837) (163,844) (164,851) (165,857) (166,864) (167,871) (168,878)
    (169,884) (170,891) (171,898) (172,904) (173,911) (174,918) (175,924) (176,931)
    (177,938) (178,944) (179,951) (180,958) (181,965) (182,972) (183,978) (184,985)
    (185,992) (186,999) (187,1006) (188,1012) (189,1019) (190,1026) (191,1033) (192,1040)
    (193,1047) (194,1054) (195,1060) (196,1067) (197,1074) (198,1081) (199,1088) (200,1095)
    (201,1102) (202,1109) (203,1115) (204,1122) (205,1129) (206,1136) (207,1143) (208,1150)
    (209,1157) (210,1164) (211,1171) (212,1178) (213,1185) (214,1192) (215,1199) (216,1205)
    (217,1212) (218,1219) (219,1226) (220,1234) (221,1241) (222,1248) (223,1255) (224,1262)
    (225,1269) (226,1276) (227,1283) (228,1290) (229,1297) (230,1304) (231,1311) (232,1318)
    (233,1325) (234,1332) (235,1339) (236,1346) (237,1353) (238,1360) (239,1367) (240,1374)
    (241,1381) (242,1388) (243,1395) (244,1402) (245,1409) (246,1416) (247,1424) (248,1431)
    (249,1438) (250,1445) (251,1453) (252,1460) (253,1468) (254,1475) (255,1482) (256,1490)
    (257,1497) (258,1505) (259,1512) (260,1519) (261,1526) (262,1534) (263,1542) (264,1549)
    (265,1556) (266,1563) (267,1571) (268,1579) (269,1586) (270,1594) (271,1601) (272,1609)
    (273,1616) (274,1624) (275,1631) (276,1639) (277,1647) (278,1654) (279,1662) (280,1670)
    (281,1678) (282,1686) (283,1693) (284,1700) (285,1707) (286,1715) (287,1723) (288,1731)
    (289,1739) (290,1746) (291,1754) (292,1762) (293,1770) (294,1778) (295,1785) (296,1792)
    (297,1799) (298,1807) (299,1815) (300,1822) (301,1830) (302,1837) (303,1845) (304,1853)
    (305,1861) (306,1869) (307,1876) (308,1884) (309,1892) (310,1900) (311,1908) (312,1915)
    (313,1922) (314,1929) (315,1937) (316,1945) (317,1953) (318,1961) (319,1968) (320,1976)
    (321,1984) (322,1992) (323,2000) (324,2007) (325,2015) (326,2022) (327,2030) (328,2038)
    (329,2045) (330,2053) (331,2060) (332,2068) (333,2076) (334,2084) (335,2092) (336,2099)
    (337,2107) (338,2115) (339,2123) (340,2130) (341,2138) (342,2146) (343,2154) (344,2162)
    (345,2170) (346,2178) (347,2186) (348,2194) (349,2202) (350,2210) (351,2218) (352,2226)
    (353,2234) (354,2242) (355,2250) (356,2258) (357,2265) (358,2273) (359,2281) (360,2289)
    (361,2297) (362,2304) (363,2312) (364,2320) (365,2328) (366,2336) (367,2343) (368,2351)
    (369,2359) (370,2367) (371,2375) (372,2382) (373,2390) (374,2398) (375,2406) (376,2414)
    (377,2421) (378,2429) (379,2438) (380,2446) (381,2454) (382,2462) (383,2470) (384,2478)
    (385,2486) (386,2494) (387,2502) (388,2509) (389,2517) (390,2525) (391,2533) (392,2541)
    (393,2550) (394,2558) (395,2566) (396,2574) (397,2582) (398,2590) (399,2598) (400,2605)
    (401,2613) (402,2621) (403,2629) (404,2637) (405,2644) (406,2652) (407,2660) (408,2668)
    (409,2676) (410,2683) (411,2691) (412,2699) (413,2707) (414,2715) (415,2722) (416,2730)
    (417,2738) (418,2746) (419,2754) (420,2761) (421,2769) (422,2778) (423,2786) (424,2794)
    (425,2802) (426,2810) (427,2818) (428,2826) (429,2834) (430,2842) (431,2849) (432,2857)
    (433,2865) (434,2874) (435,2882) (436,2890) (437,2898) (438,2906) (439,2914) (440,2922)
    (441,2930) (442,2938) (443,2945) (444,2953) (445,2961) (446,2969) (447,2977) (448,2985)
    (449,2993) (450,3001) (451,3009) (452,3017) (453,3025) (454,3033) (455,3041) (456,3049)
    (457,3057) (458,3065) (459,3074) (460,3082) (461,3091) (462,3099) (463,3108) (464,3115)
    (465,3123) (466,3131) (467,3139) (468,3147) (469,3155) (470,3163) (471,3171) (472,3179)
    (473,3188) (474,3196) (475,3204) (476,3211) (477,3219) (478,3227) (479,3235) (480,3243)
    (481,3251) (482,3259) (483,3268) (484,3276) (485,3284) (486,3292) (487,3300) (488,3307)
    (489,3315) (490,3323) (491,3331) (492,3339) (493,3348) (494,3356) (495,3364) (496,3372)
    (497,3380) (498,3388) (499,3396) (500,3403) (501,3411) (502,3419) (503,3428) (504,3436)
    (505,3444) (506,3452) (507,3460) (508,3468) (509,3476) (510,3484) (511,3492) (512,3499)
    (513,3508) (514,3516) (515,3524) (516,3532) (517,3540) (518,3549) (519,3557) (520,3566)
    (521,3573) (522,3581) (523,3589) (524,3597) (525,3605) (526,3613) (527,3621) (528,3630)
    (529,3638) (530,3646) (531,3654) (532,3662) (533,3669) (534,3677) (535,3685) (536,3693)
    (537,3701) (538,3710) (539,3718) (540,3726) (541,3734) (542,3743) (543,3751) (544,3760)
    (545,3768) (546,3776) (547,3784) (548,3792) (549,3801) (550,3809) (551,3817) (552,3824)
    (553,3832) (554,3840) (555,3848) (556,3856) (557,3864) (558,3872) (559,3881) (560,3889)
    (561,3898) (562,3905) (563,3913) (564,3922) (565,3930) (566,3939) (567,3947) (568,3955)
    (569,3963) (570,3972) (571,3980) (572,3988) (573,3996) (574,4004) (575,4012) (576,4021)
    (577,4029) (578,4037) (579,4045) (580,4053) (581,4061) (582,4069) (583,4078) (584,4086)
    (585,4095) (586,4103) (587,4112) (588,4119) (589,4127) (590,4135) (591,4143) (592,4151)
    (593,4159) (594,4167) (595,4176) (596,4184) (597,4193) (598,4201) (599,4210) (600,4218)
    (601,4226) (602,4234) (603,4242) (604,4251) (605,4259) (606,4267) (607,4275) (608,4283)
    (609,4292) (610,4300) (611,4309) (612,4317) (613,4326) (614,4333) (615,4341) (616,4349)
    (617,4357) (618,4365) (619,4373) (620,4381) (621,4389) (622,4397) (623,4406) (624,4414)
    (625,4422) (626,4430) (627,4438) (628,4447) (629,4455) (630,4464) (631,4472) (632,4481)
    (633,4489) (634,4497) (635,4505) (636,4514) (637,4522) (638,4531) (639,4540) (640,4547)
    (641,4555) (642,4564) (643,4572) (644,4580) (645,4588) (646,4596) (647,4605) (648,4613)
    (649,4621) (650,4629) (651,4637) (652,4646) (653,4654) (654,4663) (655,4671) (656,4680)
    (657,4688) (658,4696) (659,4704) (660,4713) (661,4721) (662,4730) (663,4739) (664,4747)
    (665,4755) (666,4763) (667,4771) (668,4780) (669,4789) (670,4798) (671,4805) (672,4813)
    (673,4821) (674,4829) (675,4837) (676,4846) (677,4855) (678,4863) (679,4872) (680,4881)
    (681,4890) (682,4898) (683,4907) (684,4916) (685,4925) (686,4934) (687,4942) (688,4951)
    (689,4960) (690,4969) (691,4977) (692,4986) (693,4995) (694,5004) (695,5013) (696,5021)
    (697,5030) (698,5039) (699,5048) (700,5057) (701,5066) (702,5074) (703,5083) (704,5092)
    (705,5101) (706,5110) (707,5119) (708,5128) (709,5136) (710,5145) (711,5154) (712,5163)
    (713,5171) (714,5180) (715,5189) (716,5198) (717,5207) (718,5216) (719,5224) (720,5233)
    (721,5242) (722,5251) (723,5260) (724,5269) (725,5277) (726,5286) (727,5295) (728,5304)
    (729,5313) (730,5322) (731,5330) (732,5339) (733,5348) (734,5357) (735,5365) (736,5374)
    (737,5383) (738,5392) (739,5401) (740,5410) (741,5418) (742,5427) (743,5436) (744,5445)
    (745,5454) (746,5463) (747,5471) (748,5480) (749,5489) (750,5498) (751,5507) (752,5516)
    (753,5524) (754,5533) (755,5542) (756,5551) (757,5560) (758,5569) (759,5577) (760,5586)
    (761,5595) (762,5604) (763,5613) (764,5622) (765,5631) (766,5640) (767,5649) (768,5658)
    (769,5666) (770,5675) (771,5684) (772,5693) (773,5702) (774,5711) (775,5719) (776,5728)
    (777,5737) (778,5746) (779,5755) (780,5764) (781,5773) (782,5782) (783,5791) (784,5800)
    (785,5808) (786,5817) (787,5826) (788,5835) (789,5844) (790,5853) (791,5862) (792,5871)
    (793,5880) (794,5889) (795,5898) (796,5907) (797,5916) (798,5925) (799,5934) (800,5943)
    (801,5952) (802,5961) (803,5969) (804,5978) (805,5987) (806,5996) (807,6005) (808,6014)
    (809,6023) (810,6032) (811,6041) (812,6050) (813,6059) (814,6068) (815,6077) (816,6086)
    (817,6095) (818,6104) (819,6113) (820,6122) (821,6131) (822,6140) (823,6149) (824,6158)
    (825,6167) (826,6176) (827,6185) (828,6194) (829,6202) (830,6211) (831,6220) (832,6229)
    (833,6238) (834,6247) (835,6256) (836,6264) (837,6273) (838,6282) (839,6291) (840,6300)
    (841,6309) (842,6318) (843,6327) (844,6336) (845,6345) (846,6354) (847,6363) (848,6372)
    (849,6381) (850,6390) (851,6399) (852,6408) (853,6417) (854,6426) (855,6434) (856,6443)
    (857,6452) (858,6461) (859,6470) (860,6479) (861,6488) (862,6497) (863,6506) (864,6515)
    (865,6524) (866,6533) (867,6542) (868,6551) (869,6560) (870,6569) (871,6578) (872,6587)
    (873,6596) (874,6605) (875,6614) (876,6623) (877,6632) (878,6641) (879,6650) (880,6659)
    (881,6668) (882,6677) (883,6686) (884,6695) (885,6704) (886,6713) (887,6722) (888,6731)
    (889,6739) (890,6748) (891,6757) (892,6766) (893,6775) (894,6784) (895,6793) (896,6802)
    (897,6811) (898,6820) (899,6829) (900,6838) (901,6847) (902,6856) (903,6865) (904,6874)
    (905,6883) (906,6892) (907,6901) (908,6910) (909,6919) (910,6928) (911,6937) (912,6946)
    (913,6955) (914,6964) (915,6973) (916,6982) (917,6991) (918,7000) (919,7009) (920,7018)
    (921,7027) (922,7036) (923,7045) (924,7054) (925,7063) (926,7072) (927,7081) (928,7090)
    (929,7100) (930,7109) (931,7118) (932,7127) (933,7136) (934,7145) (935,7154) (936,7163)
    (937,7172) (938,7181) (939,7190) (940,7199) (941,7208) (942,7217) (943,7226) (944,7235)
    (945,7244) (946,7253) (947,7262) (948,7271) (949,7280) (950,7289) (951,7298) (952,7308)
    (953,7317) (954,7327) (955,7336) (956,7346) (957,7355) (958,7364) (959,7373) (960,7383)
    (961,7392) (962,7401) (963,7410) (964,7420) (965,7429) (966,7439) (967,7448) (968,7458)
    (969,7467) (970,7476) (971,7485) (972,7495) (973,7504) (974,7513) (975,7522) (976,7532)
    (977,7541) (978,7550) (979,7559) (980,7569) (981,7578) (982,7587) (983,7596) (984,7606)
    (985,7615) (986,7624) (987,7634) (988,7643) (989,7652) (990,7661) (991,7671) (992,7680)
    (993,7690) (994,7699) (995,7708) (996,7717) (997,7727) (998,7736) (999,7746) (1000,7755)
  };
  % Sample 2.108299576683 n^1.188347693627 every ten points.
  \draw[fitcurve] plot coordinates {
    (400,2606.6595) (410,2684.2811) (420,2762.2601) (430,2840.5896) (440,2919.2629)
    (450,2998.2738) (460,3077.6161) (470,3157.2840) (480,3237.2718) (490,3317.5741)
    (500,3398.1856) (510,3479.1015) (520,3560.3167) (530,3641.8266) (540,3723.6268)
    (550,3805.7127) (560,3888.0803) (570,3970.7254) (580,4053.6440) (590,4136.8323)
    (600,4220.2867) (610,4304.0034) (620,4387.9791) (630,4472.2102) (640,4556.6935)
    (650,4641.4259) (660,4726.4041) (670,4811.6253) (680,4897.0863) (690,4982.7843)
    (700,5068.7167) (710,5154.8805) (720,5241.2733) (730,5327.8923) (740,5414.7351)
    (750,5501.7993) (760,5589.0824) (770,5676.5820) (780,5764.2960) (790,5852.2220)
    (800,5940.3579) (810,6028.7016) (820,6117.2509) (830,6206.0038) (840,6294.9584)
    (850,6384.1127) (860,6473.4648) (870,6563.0127) (880,6652.7548) (890,6742.6891)
    (900,6832.8139) (910,6923.1276) (920,7013.6284) (930,7104.3146) (940,7195.1847)
    (950,7286.2371) (960,7377.4702) (970,7468.8824) (980,7560.4724) (990,7652.2385)
    (1000,7744.1794)
  };
  \fill[atlasbg] (9,7120) rectangle (513,8310);
  \draw[counts] (18,8000) -- (58,8000);
  \draw[fitcurve] (18,7420) -- (58,7420);
  \node[anchor=west,atlasdata] at (74,8000) {Planar constructions};
  \node[anchor=west,atlasdata] at (74,7420)
    {Fit $2.1083\,n^{1.1883}$\quad $(400\le n\le 1{,}000)$};
\end{tikzpicture}%
}
\endgroup
\caption{Unit pairs in the $1{,}000$ planar constructions of Appendix~\ref{app:plane} (solid) and the power law fitted to the last $601$ counts (dashed).}
\label{fig:planar-growth}
\end{figure}

Rodis~\cite{Rodis2026} used other methods to explore even larger graphs, and found $N=2{,}411{,}001$ points in $\QQ^2$ determining $M=33{,}237{,}700$ unit pairs. His exponent $\log M/\log N\approx 1.1785$ is close to $1.1883$, but there is an important distinction between the two calculations due to our constant. If $b(n)=Cn^\alpha$, then $\log b(n)/\log n=\alpha+\log C/\log n$. Thus even for an exact power law the quotient depends on $n$ unless $C=1$, Rodis's calculation would not have fit all of the data as well, and would have given the exponent $\log(7{,}755)/\log(1{,}000)\approx 1.2965$ for our largest construction.

Since each direction accounts for fewer than $n$ unit pairs, a construction with $n^{1+\delta}$ such pairs must use more than $n^\delta$ distinct directions. Our constructions can overcome this by using different modules over $\QQ$, although we tested searches up to $4{,}000$ points without encountering a point set outside the coordinate field $\QQ(\sqrt{2},\sqrt{3},\sqrt{19})$ that improves on the sets we found within. But much more research is needed on point sets of that size.

\section*{Declaration of generative AI use}

This manuscript was developed with substantial assistance from OpenAI ChatGPT/Codex. The implementations of all updated coding aspects of this project were created by ChatGPT 6.3 Astra. ChatGPT 6 Astra was also used for testing ideas, and in particular, it is responsible for all ideas in the optimality portion of this paper, and wrote the current version of Section 4. The author takes full responsibility for all content in the article, and an improved exposition will follow soon along with further explorations.

\bibliographystyle{plain}
\bibliography{bibliography}

\clearpage
\appendix

\section{The modules used in the search}
\label{app:lower-certificates-app}

Our search logs record optimisation runs on finite subsets of at least $1{,}215$ distinct additive modules in $\RR^2$ and at least $1{,}509$ in $\RR^3$. We count the ambient modules up to Euclidean congruence, so varying the radius of a host or the number of layers within a fixed module does not increase the count. Including preliminary trials, in which we only evaluated prescribed configurations and found them immediately unpromising, raises the planar count to at least $2{,}377$. 

Far fewer coordinate maps suffice for the final constructions in the tables. In $\RR^3$ the scaled integer test of Section~\ref{sec:spatial-certificates} covers $98$ of the $100$ cases, while the quadratic test (in the same section) is needed only for $n=51$ and $52$. In the plane, a single module of rank six accounts for every selected construction from $676$ to $1{,}000$ points. In total there are 5 modules used.

In this appendix we derive the remaining checks for the 2D modules used. For each $1\le n\le1{,}000$, let $P_n$ be the set supplied in the planar archive. There are five coordinate maps from integer lattices into $\RR^2$ used to represent these sets, and each map is additive. Therefore throughout the section, the letters in a distance test denote the entries of a difference between points, such as $a:=a_1-a_2$ if $a_1$ and $a_2$ are the first coordinates of two points.

Identify the plane with $\mathbb C$ and put
$$
\omega=\frac{1+i\sqrt3}{2},\qquad T(a,b)=a+b\omega,\qquad Q(a,b)=|T(a,b)|^2=a^2+ab+b^2.
$$
The image $\Lambda=T(\ZZ^2)$ is the triangular lattice. In particular, each term of the form $vT(a,b)$ contributes two integer parameters, corresponding to the vectors $v$ and $\omega v$.

\begin{itemize}
\item \emph{The triangular and Moser lattices.}
For $1\le n\le8$ we use $T$ itself, so the unit test is simply $Q(a,b)=1$. For $9\le n\le98$, not including $n=36$, we use the Moser lattice of Engel et al.~\cite{EngelEtAl2025} and others, which is parametrised by
$$
\Phi_{\mathrm{Mos}}(a,b,c,d)=T(a,b)+\eta T(c,d),\qquad \eta=\frac{5+i\sqrt{11}}6.
$$
Expanding the squared modulus gives
$$
6|\Phi_{\mathrm{Mos}}|^2=6Q(a,b)+6Q(c,d)+5(2ac+ad+bc+2bd)+\sqrt{33}(bc-ad).
$$
Thus a pair is a unit pair exactly when $bc=ad$, and the rational part on the right equals $6$.
\item 
\emph{The exceptional construction at $n=36$.}
This set also comes from copies of the triangular lattice. Put $t=\sqrt[3]{3}$ and $r=\sqrt{36t-3t^2}$, taking positive roots, and let
$$
\rho=1-\frac{t}{6}-\frac{i\sqrt3\,r}{18},\qquad \sigma=\frac{(1+3t-t^2)r}{30} +\frac{i\sqrt3\,(3+t-t^2)}{6}.
$$
The $36$ points lie in the image of
$$ 
\Phi_{36}(a,b,c,d,e,f)=T(a,b)+\rho T(c,d)+\sigma T(e,f).
$$
To relate these six parameters to the twelve entries in each archived row, write $180\Phi_{36}=X+i\sqrt3\,Y$. Both $X$ and $Y$ have integer coefficients in the ordered basis
\begin{equation}
\label{eq:36basis}
1,\ t,\ t^2,\ r,\ rt,\ rt^2.
\end{equation}
The archive records first the six coefficients of $X$ and then those of $Y$. To test a difference, expand $X^2+3Y^2$, replacing $r^2$ by $36t-3t^2$ and $t^3$ by $3$. The pair is a unit pair precisely when the six resulting coefficients are $(180^2,0,0,0,0,0)$. Indeed, $t$ has degree three, and $36t-3t^2$ is not a square in $\QQ(t)$ since its norm is $81(12^3-3)=139{,}725$, a nonsquare. This proves the required linear independence of the basis in Equation~\eqref{eq:36basis}. It also lets us verify that $\Phi_{36}$ is injective. If its value is zero, comparing the $t^2$ coefficients of $X$ and $Y$ gives $f=e=0$. The $t$ coefficients then give $c=d=0$, leaving $T(a,b)=0$.
\item 
\emph{The principal module.} 
This module and check is explained in \ref{sec:lower-certificates} already. For $99\le n\le675$ we use $\mathcal M=\Phi(\ZZ^4)$, where $K=\QQ(\sqrt2,\sqrt3)$ and
\begin{equation}\label{eq:lower-module-app}
\Phi(a,b,c,d)=\frac{14a+5c+(42b+33d)\sqrt2+i\sqrt3(c+d\sqrt2)}{14}.
\end{equation}
Both Cartesian coordinates belong to $K$. To see the triangular lattices in this formula, put $\lambda=(5+i\sqrt3)/14$ and $\mu=\sqrt2(-9+i\sqrt3)/14$. Then
$$
\Phi(a,b,c,d)=\lambda T(3a+c,-a)+\mu T(-4b-3d,-b-d).
$$
Both changes of integer variables have determinant one, so $\mathcal M=\lambda\Lambda+\mu\Lambda$. With $A=14a+5c$ and $B=42b+33d$, the unit test is
\begin{equation}\label{eq:lower-unit-app}
 A^2+2B^2+3c^2+6d^2=196,\qquad AB+3cd=0.
\end{equation}
\item 
\emph{The layered module.}
For $676\le n\le1{,}000$ we add two generators to $\mathcal M$. With the translation $z$ of Section~\ref{sec:lower-layers}, the map is
$$ 
\Phi_{19}(a,b,c,d,j,k)=\Phi(a,b,c,d)+zT(j,k),\qquad z=\frac{5+i\sqrt3}{14}\cdot \frac{3+i\sqrt{19}}2.
$$
Fixing $(j,k)$ selects a layer. For $0\ne w\in\Lambda$, the coefficient of $\sqrt{19}$ in $zw$ is $i\lambda w/2\ne0$. Since $\sqrt{19}\notin K$, we have $z\Lambda\cap(K+iK)=\{0\}$, so the two new generators $z,\omega z$ raise the rank from four to six. Writing out the two coordinates gives
$$
84\Phi_{19}=A+B\sqrt2+C\sqrt{57} +i\sqrt3\,(D+E\sqrt2+F\sqrt{57}),
$$
where
$$
\begin{aligned}
A&=84a+30c+45j+9k, &B&=252b+198d, &C&=-3j-9k,\\
D&=6c+9j+27k,      &E&=6d,        &F&=5j+k.
\end{aligned}
$$
The eight entries in the archived row are $(A,B,C,0,D,E,F,0)$. In particular, $j=(C+9F)/42$ and $k=-(5C+3F)/42$ recover the layer index. Equating coefficients of $1,\sqrt2,\sqrt{57},\sqrt{114}$ in the squared modulus gives the following four integer tests
$$
\begin{aligned}
A^2+2B^2+57C^2+3(D^2+2E^2+57F^2)&=84^2,\\
AB+3DE=AC+3DF=BC+3EF&=0.
\end{aligned}
$$
Setting $j=k=0$ recovers~\eqref{eq:lower-unit-app} after rescaling.
\end{itemize}

\clearpage

\section{Lower bounds in the plane}\label{app:plane}

We list $e(P_n)$ for the planar sets in the proof of Theorem~\ref{thm:planar}.

\medskip
% Each pair of columns reads downwards.
\begingroup
\footnotesize
\renewcommand{\arraystretch}{0.94}
\setlength{\aboverulesep}{0pt}
\setlength{\belowrulesep}{0pt}
\setlength{\tabcolsep}{3pt}
\noindent\begin{tabularx}{\linewidth}{|*{4}{C|C||}C|C|}
\toprule
\rule[-5pt]{0pt}{15pt}%
$n$ & $u(n)\geq$ & $n$ & $u(n)\geq$ & $n$ & $u(n)\geq$ &
$n$ & $u(n)\geq$ & $n$ & $u(n)\geq$ \\
\midrule
\rule{0pt}{9pt}%
   1 &    \textbf{0} &   51 &  188 &  101 &  447 &  151 &  763 &  201 & 1102 \\
   2 &    \textbf{1} &   52 &  192 &  102 &  453 &  152 &  770 &  202 & 1109 \\
   3 &    \textbf{3} &   53 &  197 &  103 &  459 &  153 &  777 &  203 & 1115 \\
   4 &    \textbf{5} &   54 &  202 &  104 &  465 &  154 &  783 &  204 & 1122 \\
   5 &    \textbf{7} &   55 &  206 &  105 &  472 &  155 &  790 &  205 & 1129 \\
   6 &    \textbf{9} &   56 &  211 &  106 &  478 &  156 &  797 &  206 & 1136 \\
   7 &   \textbf{12} &   57 &  216 &  107 &  484 &  157 &  803 &  207 & 1143 \\
   8 &   \textbf{14} &   58 &  221 &  108 &  490 &  158 &  810 &  208 & 1150 \\
   9 &   \textbf{18} &   59 &  226 &  109 &  496 &  159 &  817 &  209 & 1157 \\
  10 &   \textbf{20} &   60 &  231 &  110 &  502 &  160 &  824 &  210 & 1164 \\
\addlinespace[3pt]
  11 &   \textbf{23} &   61 &  235 &  111 &  508 &  161 &  830 &  211 & 1171 \\
  12 &   \textbf{27} &   62 &  240 &  112 &  514 &  162 &  837 &  212 & 1178 \\
  13 &   \textbf{30} &   63 &  246 &  113 &  521 &  163 &  844 &  213 & 1185 \\
  14 &   \textbf{33} &   64 &  252 &  114 &  527 &  164 &  851 &  214 & 1192 \\
  15 &   \textbf{37} &   65 &  256 &  115 &  533 &  165 &  857 &  215 & 1199 \\
  16 &   \textbf{41} &   66 &  261 &  116 &  539 &  166 &  864 &  216 & 1205 \\
  17 &   \textbf{43} &   67 &  266 &  117 &  546 &  167 &  871 &  217 & 1212 \\
  18 &   \textbf{46} &   68 &  271 &  118 &  552 &  168 &  878 &  218 & 1219 \\
  19 &   \textbf{50} &   69 &  276 &  119 &  558 &  169 &  884 &  219 & 1226 \\
  20 &   \textbf{54} &   70 &  281 &  120 &  564 &  170 &  891 &  220 & 1234 \\
\addlinespace[3pt]
  21 &   \textbf{57} &   71 &  286 &  121 &  571 &  171 &  898 &  221 & 1241 \\
  22 &   \textbf{60} &   72 &  291 &  122 &  577 &  172 &  904 &  222 & 1248 \\
  23 &   \textbf{64} &   73 &  296 &  123 &  583 &  173 &  911 &  223 & 1255 \\
  24 &   \textbf{68} &   74 &  301 &  124 &  590 &  174 &  918 &  224 & 1262 \\
  25 &   \textbf{72} &   75 &  306 &  125 &  596 &  175 &  924 &  225 & 1269 \\
  26 &   \textbf{76} &   76 &  312 &  126 &  602 &  176 &  931 &  226 & 1276 \\
  27 &   \textbf{81} &   77 &  317 &  127 &  608 &  177 &  938 &  227 & 1283 \\
  28 &   \textbf{85} &   78 &  322 &  128 &  615 &  178 &  944 &  228 & 1290 \\
  29 &   89 &   79 &  327 &  129 &  621 &  179 &  951 &  229 & 1297 \\
  30 &   93 &   80 &  332 &  130 &  627 &  180 &  958 &  230 & 1304 \\
\addlinespace[3pt]
  31 &   97 &   81 &  338 &  131 &  634 &  181 &  965 &  231 & 1311 \\
  32 &  101 &   82 &  345 &  132 &  640 &  182 &  972 &  232 & 1318 \\
  33 &  105 &   83 &  350 &  133 &  647 &  183 &  978 &  233 & 1325 \\
  34 &  109 &   84 &  355 &  134 &  653 &  184 &  985 &  234 & 1332 \\
  35 &  114 &   85 &  360 &  135 &  660 &  185 &  992 &  235 & 1339 \\
  36 &  119 &   86 &  365 &  136 &  666 &  186 &  999 &  236 & 1346 \\
  37 &  123 &   87 &  370 &  137 &  672 &  187 & 1006 &  237 & 1353 \\
  38 &  128 &   88 &  375 &  138 &  679 &  188 & 1012 &  238 & 1360 \\
  39 &  132 &   89 &  380 &  139 &  685 &  189 & 1019 &  239 & 1367 \\
  40 &  137 &   90 &  385 &  140 &  692 &  190 & 1026 &  240 & 1374 \\
\addlinespace[3pt]
  41 &  141 &   91 &  390 &  141 &  698 &  191 & 1033 &  241 & 1381 \\
  42 &  146 &   92 &  396 &  142 &  705 &  192 & 1040 &  242 & 1388 \\
  43 &  150 &   93 &  401 &  143 &  711 &  193 & 1047 &  243 & 1395 \\
  44 &  155 &   94 &  406 &  144 &  718 &  194 & 1054 &  244 & 1402 \\
  45 &  160 &   95 &  412 &  145 &  724 &  195 & 1060 &  245 & 1409 \\
  46 &  164 &   96 &  418 &  146 &  731 &  196 & 1067 &  246 & 1416 \\
  47 &  169 &   97 &  423 &  147 &  737 &  197 & 1074 &  247 & 1424 \\
  48 &  174 &   98 &  429 &  148 &  744 &  198 & 1081 &  248 & 1431 \\
  49 &  180 &   99 &  435 &  149 &  750 &  199 & 1088 &  249 & 1438 \\
  50 &  183 &  100 &  441 &  150 &  757 &  200 & 1095 &  250 & 1445 \\
\bottomrule
\end{tabularx}\par
\endgroup

\clearpage
\noindent\textit{Appendix A. Lower bounds in the plane (continued)}\hfill \( 251\leq n\leq 500\)
\par\medskip
\begingroup
\footnotesize
\renewcommand{\arraystretch}{0.94}
\setlength{\aboverulesep}{0pt}
\setlength{\belowrulesep}{0pt}
\setlength{\tabcolsep}{3pt}
\noindent\begin{tabularx}{\linewidth}{|*{4}{C|C||}C|C|}
\toprule
\rule[-5pt]{0pt}{15pt}%
$n$ & $u(n)\geq$ & $n$ & $u(n)\geq$ & $n$ & $u(n)\geq$ &
$n$ & $u(n)\geq$ & $n$ & $u(n)\geq$ \\
\midrule
\rule{0pt}{9pt}%
 251 & 1453 &  301 & 1830 &  351 & 2218 &  401 & 2613 &  451 & 3009 \\
 252 & 1460 &  302 & 1837 &  352 & 2226 &  402 & 2621 &  452 & 3017 \\
 253 & 1468 &  303 & 1845 &  353 & 2234 &  403 & 2629 &  453 & 3025 \\
 254 & 1475 &  304 & 1853 &  354 & 2242 &  404 & 2637 &  454 & 3033 \\
 255 & 1482 &  305 & 1861 &  355 & 2250 &  405 & 2644 &  455 & 3041 \\
 256 & 1490 &  306 & 1869 &  356 & 2258 &  406 & 2652 &  456 & 3049 \\
 257 & 1497 &  307 & 1876 &  357 & 2265 &  407 & 2660 &  457 & 3057 \\
 258 & 1505 &  308 & 1884 &  358 & 2273 &  408 & 2668 &  458 & 3065 \\
 259 & 1512 &  309 & 1892 &  359 & 2281 &  409 & 2676 &  459 & 3074 \\
 260 & 1519 &  310 & 1900 &  360 & 2289 &  410 & 2683 &  460 & 3082 \\
\addlinespace[3pt]
 261 & 1526 &  311 & 1908 &  361 & 2297 &  411 & 2691 &  461 & 3091 \\
 262 & 1534 &  312 & 1915 &  362 & 2304 &  412 & 2699 &  462 & 3099 \\
 263 & 1542 &  313 & 1922 &  363 & 2312 &  413 & 2707 &  463 & 3108 \\
 264 & 1549 &  314 & 1929 &  364 & 2320 &  414 & 2715 &  464 & 3115 \\
 265 & 1556 &  315 & 1937 &  365 & 2328 &  415 & 2722 &  465 & 3123 \\
 266 & 1563 &  316 & 1945 &  366 & 2336 &  416 & 2730 &  466 & 3131 \\
 267 & 1571 &  317 & 1953 &  367 & 2343 &  417 & 2738 &  467 & 3139 \\
 268 & 1579 &  318 & 1961 &  368 & 2351 &  418 & 2746 &  468 & 3147 \\
 269 & 1586 &  319 & 1968 &  369 & 2359 &  419 & 2754 &  469 & 3155 \\
 270 & 1594 &  320 & 1976 &  370 & 2367 &  420 & 2761 &  470 & 3163 \\
\addlinespace[3pt]
 271 & 1601 &  321 & 1984 &  371 & 2375 &  421 & 2769 &  471 & 3171 \\
 272 & 1609 &  322 & 1992 &  372 & 2382 &  422 & 2778 &  472 & 3179 \\
 273 & 1616 &  323 & 2000 &  373 & 2390 &  423 & 2786 &  473 & 3188 \\
 274 & 1624 &  324 & 2007 &  374 & 2398 &  424 & 2794 &  474 & 3196 \\
 275 & 1631 &  325 & 2015 &  375 & 2406 &  425 & 2802 &  475 & 3204 \\
 276 & 1639 &  326 & 2022 &  376 & 2414 &  426 & 2810 &  476 & 3211 \\
 277 & 1647 &  327 & 2030 &  377 & 2421 &  427 & 2818 &  477 & 3219 \\
 278 & 1654 &  328 & 2038 &  378 & 2429 &  428 & 2826 &  478 & 3227 \\
 279 & 1662 &  329 & 2045 &  379 & 2438 &  429 & 2834 &  479 & 3235 \\
 280 & 1670 &  330 & 2053 &  380 & 2446 &  430 & 2842 &  480 & 3243 \\
\addlinespace[3pt]
 281 & 1678 &  331 & 2060 &  381 & 2454 &  431 & 2849 &  481 & 3251 \\
 282 & 1686 &  332 & 2068 &  382 & 2462 &  432 & 2857 &  482 & 3259 \\
 283 & 1693 &  333 & 2076 &  383 & 2470 &  433 & 2865 &  483 & 3268 \\
 284 & 1700 &  334 & 2084 &  384 & 2478 &  434 & 2874 &  484 & 3276 \\
 285 & 1707 &  335 & 2092 &  385 & 2486 &  435 & 2882 &  485 & 3284 \\
 286 & 1715 &  336 & 2099 &  386 & 2494 &  436 & 2890 &  486 & 3292 \\
 287 & 1723 &  337 & 2107 &  387 & 2502 &  437 & 2898 &  487 & 3300 \\
 288 & 1731 &  338 & 2115 &  388 & 2509 &  438 & 2906 &  488 & 3307 \\
 289 & 1739 &  339 & 2123 &  389 & 2517 &  439 & 2914 &  489 & 3315 \\
 290 & 1746 &  340 & 2130 &  390 & 2525 &  440 & 2922 &  490 & 3323 \\
\addlinespace[3pt]
 291 & 1754 &  341 & 2138 &  391 & 2533 &  441 & 2930 &  491 & 3331 \\
 292 & 1762 &  342 & 2146 &  392 & 2541 &  442 & 2938 &  492 & 3339 \\
 293 & 1770 &  343 & 2154 &  393 & 2550 &  443 & 2945 &  493 & 3348 \\
 294 & 1778 &  344 & 2162 &  394 & 2558 &  444 & 2953 &  494 & 3356 \\
 295 & 1785 &  345 & 2170 &  395 & 2566 &  445 & 2961 &  495 & 3364 \\
 296 & 1792 &  346 & 2178 &  396 & 2574 &  446 & 2969 &  496 & 3372 \\
 297 & 1799 &  347 & 2186 &  397 & 2582 &  447 & 2977 &  497 & 3380 \\
 298 & 1807 &  348 & 2194 &  398 & 2590 &  448 & 2985 &  498 & 3388 \\
 299 & 1815 &  349 & 2202 &  399 & 2598 &  449 & 2993 &  499 & 3396 \\
 300 & 1822 &  350 & 2210 &  400 & 2605 &  450 & 3001 &  500 & 3403 \\
\bottomrule
\end{tabularx}\par
\endgroup

\clearpage
\noindent\textit{Appendix A. Lower bounds in the plane (continued)}\hfill \( 501\leq n\leq 750\)
\par\medskip
\begingroup
\footnotesize
\renewcommand{\arraystretch}{0.94}
\setlength{\aboverulesep}{0pt}
\setlength{\belowrulesep}{0pt}
\setlength{\tabcolsep}{3pt}
\noindent\begin{tabularx}{\linewidth}{|*{4}{C|C||}C|C|}
\toprule
\rule[-5pt]{0pt}{15pt}%
$n$ & $u(n)\geq$ & $n$ & $u(n)\geq$ & $n$ & $u(n)\geq$ &
$n$ & $u(n)\geq$ & $n$ & $u(n)\geq$ \\
\midrule
\rule{0pt}{9pt}%
 501 & 3411 &  551 & 3817 &  601 & 4226 &  651 & 4637 &  701 & 5066 \\
 502 & 3419 &  552 & 3824 &  602 & 4234 &  652 & 4646 &  702 & 5074 \\
 503 & 3428 &  553 & 3832 &  603 & 4242 &  653 & 4654 &  703 & 5083 \\
 504 & 3436 &  554 & 3840 &  604 & 4251 &  654 & 4663 &  704 & 5092 \\
 505 & 3444 &  555 & 3848 &  605 & 4259 &  655 & 4671 &  705 & 5101 \\
 506 & 3452 &  556 & 3856 &  606 & 4267 &  656 & 4680 &  706 & 5110 \\
 507 & 3460 &  557 & 3864 &  607 & 4275 &  657 & 4688 &  707 & 5119 \\
 508 & 3468 &  558 & 3872 &  608 & 4283 &  658 & 4696 &  708 & 5128 \\
 509 & 3476 &  559 & 3881 &  609 & 4292 &  659 & 4704 &  709 & 5136 \\
 510 & 3484 &  560 & 3889 &  610 & 4300 &  660 & 4713 &  710 & 5145 \\
\addlinespace[3pt]
 511 & 3492 &  561 & 3898 &  611 & 4309 &  661 & 4721 &  711 & 5154 \\
 512 & 3499 &  562 & 3905 &  612 & 4317 &  662 & 4730 &  712 & 5163 \\
 513 & 3508 &  563 & 3913 &  613 & 4326 &  663 & 4739 &  713 & 5171 \\
 514 & 3516 &  564 & 3922 &  614 & 4333 &  664 & 4747 &  714 & 5180 \\
 515 & 3524 &  565 & 3930 &  615 & 4341 &  665 & 4755 &  715 & 5189 \\
 516 & 3532 &  566 & 3939 &  616 & 4349 &  666 & 4763 &  716 & 5198 \\
 517 & 3540 &  567 & 3947 &  617 & 4357 &  667 & 4771 &  717 & 5207 \\
 518 & 3549 &  568 & 3955 &  618 & 4365 &  668 & 4780 &  718 & 5216 \\
 519 & 3557 &  569 & 3963 &  619 & 4373 &  669 & 4789 &  719 & 5224 \\
 520 & 3566 &  570 & 3972 &  620 & 4381 &  670 & 4798 &  720 & 5233 \\
\addlinespace[3pt]
 521 & 3573 &  571 & 3980 &  621 & 4389 &  671 & 4805 &  721 & 5242 \\
 522 & 3581 &  572 & 3988 &  622 & 4397 &  672 & 4813 &  722 & 5251 \\
 523 & 3589 &  573 & 3996 &  623 & 4406 &  673 & 4821 &  723 & 5260 \\
 524 & 3597 &  574 & 4004 &  624 & 4414 &  674 & 4829 &  724 & 5269 \\
 525 & 3605 &  575 & 4012 &  625 & 4422 &  675 & 4837 &  725 & 5277 \\
 526 & 3613 &  576 & 4021 &  626 & 4430 &  676 & 4846 &  726 & 5286 \\
 527 & 3621 &  577 & 4029 &  627 & 4438 &  677 & 4855 &  727 & 5295 \\
 528 & 3630 &  578 & 4037 &  628 & 4447 &  678 & 4863 &  728 & 5304 \\
 529 & 3638 &  579 & 4045 &  629 & 4455 &  679 & 4872 &  729 & 5313 \\
 530 & 3646 &  580 & 4053 &  630 & 4464 &  680 & 4881 &  730 & 5322 \\
\addlinespace[3pt]
 531 & 3654 &  581 & 4061 &  631 & 4472 &  681 & 4890 &  731 & 5330 \\
 532 & 3662 &  582 & 4069 &  632 & 4481 &  682 & 4898 &  732 & 5339 \\
 533 & 3669 &  583 & 4078 &  633 & 4489 &  683 & 4907 &  733 & 5348 \\
 534 & 3677 &  584 & 4086 &  634 & 4497 &  684 & 4916 &  734 & 5357 \\
 535 & 3685 &  585 & 4095 &  635 & 4505 &  685 & 4925 &  735 & 5365 \\
 536 & 3693 &  586 & 4103 &  636 & 4514 &  686 & 4934 &  736 & 5374 \\
 537 & 3701 &  587 & 4112 &  637 & 4522 &  687 & 4942 &  737 & 5383 \\
 538 & 3710 &  588 & 4119 &  638 & 4531 &  688 & 4951 &  738 & 5392 \\
 539 & 3718 &  589 & 4127 &  639 & 4540 &  689 & 4960 &  739 & 5401 \\
 540 & 3726 &  590 & 4135 &  640 & 4547 &  690 & 4969 &  740 & 5410 \\
\addlinespace[3pt]
 541 & 3734 &  591 & 4143 &  641 & 4555 &  691 & 4977 &  741 & 5418 \\
 542 & 3743 &  592 & 4151 &  642 & 4564 &  692 & 4986 &  742 & 5427 \\
 543 & 3751 &  593 & 4159 &  643 & 4572 &  693 & 4995 &  743 & 5436 \\
 544 & 3760 &  594 & 4167 &  644 & 4580 &  694 & 5004 &  744 & 5445 \\
 545 & 3768 &  595 & 4176 &  645 & 4588 &  695 & 5013 &  745 & 5454 \\
 546 & 3776 &  596 & 4184 &  646 & 4596 &  696 & 5021 &  746 & 5463 \\
 547 & 3784 &  597 & 4193 &  647 & 4605 &  697 & 5030 &  747 & 5471 \\
 548 & 3792 &  598 & 4201 &  648 & 4613 &  698 & 5039 &  748 & 5480 \\
 549 & 3801 &  599 & 4210 &  649 & 4621 &  699 & 5048 &  749 & 5489 \\
 550 & 3809 &  600 & 4218 &  650 & 4629 &  700 & 5057 &  750 & 5498 \\
\bottomrule
\end{tabularx}\par
\endgroup

\clearpage
\noindent\textit{Appendix A. Lower bounds in the plane (continued)}\hfill \( 751\leq n\leq 1000\)
\par\medskip
\begingroup
\footnotesize
\renewcommand{\arraystretch}{0.94}
\setlength{\aboverulesep}{0pt}
\setlength{\belowrulesep}{0pt}
\setlength{\tabcolsep}{3pt}
\noindent\begin{tabularx}{\linewidth}{|*{4}{C|C||}C|C|}
\toprule
\rule[-5pt]{0pt}{15pt}%
$n$ & $u(n)\geq$ & $n$ & $u(n)\geq$ & $n$ & $u(n)\geq$ &
$n$ & $u(n)\geq$ & $n$ & $u(n)\geq$ \\
\midrule
\rule{0pt}{9pt}%
 751 & 5507 &  801 & 5952 &  851 & 6399 &  901 & 6847 &  951 & 7298 \\
 752 & 5516 &  802 & 5961 &  852 & 6408 &  902 & 6856 &  952 & 7308 \\
 753 & 5524 &  803 & 5969 &  853 & 6417 &  903 & 6865 &  953 & 7317 \\
 754 & 5533 &  804 & 5978 &  854 & 6426 &  904 & 6874 &  954 & 7327 \\
 755 & 5542 &  805 & 5987 &  855 & 6434 &  905 & 6883 &  955 & 7336 \\
 756 & 5551 &  806 & 5996 &  856 & 6443 &  906 & 6892 &  956 & 7346 \\
 757 & 5560 &  807 & 6005 &  857 & 6452 &  907 & 6901 &  957 & 7355 \\
 758 & 5569 &  808 & 6014 &  858 & 6461 &  908 & 6910 &  958 & 7364 \\
 759 & 5577 &  809 & 6023 &  859 & 6470 &  909 & 6919 &  959 & 7373 \\
 760 & 5586 &  810 & 6032 &  860 & 6479 &  910 & 6928 &  960 & 7383 \\
\addlinespace[3pt]
 761 & 5595 &  811 & 6041 &  861 & 6488 &  911 & 6937 &  961 & 7392 \\
 762 & 5604 &  812 & 6050 &  862 & 6497 &  912 & 6946 &  962 & 7401 \\
 763 & 5613 &  813 & 6059 &  863 & 6506 &  913 & 6955 &  963 & 7410 \\
 764 & 5622 &  814 & 6068 &  864 & 6515 &  914 & 6964 &  964 & 7420 \\
 765 & 5631 &  815 & 6077 &  865 & 6524 &  915 & 6973 &  965 & 7429 \\
 766 & 5640 &  816 & 6086 &  866 & 6533 &  916 & 6982 &  966 & 7439 \\
 767 & 5649 &  817 & 6095 &  867 & 6542 &  917 & 6991 &  967 & 7448 \\
 768 & 5658 &  818 & 6104 &  868 & 6551 &  918 & 7000 &  968 & 7458 \\
 769 & 5666 &  819 & 6113 &  869 & 6560 &  919 & 7009 &  969 & 7467 \\
 770 & 5675 &  820 & 6122 &  870 & 6569 &  920 & 7018 &  970 & 7476 \\
\addlinespace[3pt]
 771 & 5684 &  821 & 6131 &  871 & 6578 &  921 & 7027 &  971 & 7485 \\
 772 & 5693 &  822 & 6140 &  872 & 6587 &  922 & 7036 &  972 & 7495 \\
 773 & 5702 &  823 & 6149 &  873 & 6596 &  923 & 7045 &  973 & 7504 \\
 774 & 5711 &  824 & 6158 &  874 & 6605 &  924 & 7054 &  974 & 7513 \\
 775 & 5719 &  825 & 6167 &  875 & 6614 &  925 & 7063 &  975 & 7522 \\
 776 & 5728 &  826 & 6176 &  876 & 6623 &  926 & 7072 &  976 & 7532 \\
 777 & 5737 &  827 & 6185 &  877 & 6632 &  927 & 7081 &  977 & 7541 \\
 778 & 5746 &  828 & 6194 &  878 & 6641 &  928 & 7090 &  978 & 7550 \\
 779 & 5755 &  829 & 6202 &  879 & 6650 &  929 & 7100 &  979 & 7559 \\
 780 & 5764 &  830 & 6211 &  880 & 6659 &  930 & 7109 &  980 & 7569 \\
\addlinespace[3pt]
 781 & 5773 &  831 & 6220 &  881 & 6668 &  931 & 7118 &  981 & 7578 \\
 782 & 5782 &  832 & 6229 &  882 & 6677 &  932 & 7127 &  982 & 7587 \\
 783 & 5791 &  833 & 6238 &  883 & 6686 &  933 & 7136 &  983 & 7596 \\
 784 & 5800 &  834 & 6247 &  884 & 6695 &  934 & 7145 &  984 & 7606 \\
 785 & 5808 &  835 & 6256 &  885 & 6704 &  935 & 7154 &  985 & 7615 \\
 786 & 5817 &  836 & 6264 &  886 & 6713 &  936 & 7163 &  986 & 7624 \\
 787 & 5826 &  837 & 6273 &  887 & 6722 &  937 & 7172 &  987 & 7634 \\
 788 & 5835 &  838 & 6282 &  888 & 6731 &  938 & 7181 &  988 & 7643 \\
 789 & 5844 &  839 & 6291 &  889 & 6739 &  939 & 7190 &  989 & 7652 \\
 790 & 5853 &  840 & 6300 &  890 & 6748 &  940 & 7199 &  990 & 7661 \\
\addlinespace[3pt]
 791 & 5862 &  841 & 6309 &  891 & 6757 &  941 & 7208 &  991 & 7671 \\
 792 & 5871 &  842 & 6318 &  892 & 6766 &  942 & 7217 &  992 & 7680 \\
 793 & 5880 &  843 & 6327 &  893 & 6775 &  943 & 7226 &  993 & 7690 \\
 794 & 5889 &  844 & 6336 &  894 & 6784 &  944 & 7235 &  994 & 7699 \\
 795 & 5898 &  845 & 6345 &  895 & 6793 &  945 & 7244 &  995 & 7708 \\
 796 & 5907 &  846 & 6354 &  896 & 6802 &  946 & 7253 &  996 & 7717 \\
 797 & 5916 &  847 & 6363 &  897 & 6811 &  947 & 7262 &  997 & 7727 \\
 798 & 5925 &  848 & 6372 &  898 & 6820 &  948 & 7271 &  998 & 7736 \\
 799 & 5934 &  849 & 6381 &  899 & 6829 &  949 & 7280 &  999 & 7746 \\
 800 & 5943 &  850 & 6390 &  900 & 6838 &  950 & 7289 & 1000 & 7755 \\
\bottomrule
\end{tabularx}\par
\endgroup

\clearpage
\section{Lower bounds in three dimensions}\label{app:space}

We list $e(S_n)$ for the spatial sets in the proof of Theorem~\ref{thm:spatial}.

\medskip
% Each pair of columns reads downwards.
\begingroup
\footnotesize
\renewcommand{\arraystretch}{0.94}
\setlength{\aboverulesep}{0pt}
\setlength{\belowrulesep}{0pt}
\setlength{\tabcolsep}{3pt}
\noindent\begin{tabularx}{\linewidth}{|*{4}{C|C||}C|C|}
\toprule
\rule[-5pt]{0pt}{15pt}%
$n$ & $u_3(n)\geq$ & $n$ & $u_3(n)\geq$ & $n$ & $u_3(n)\geq$ &
$n$ & $u_3(n)\geq$ & $n$ & $u_3(n)\geq$ \\
\midrule
\rule{0pt}{9pt}%
   1 &    0 &   21 &   78 &   41 &  201 &   61 &  350 &   81 &  538 \\
   2 &    1 &   22 &   84 &   42 &  207 &   62 &  359 &   82 &  548 \\
   3 &    3 &   23 &   90 &   43 &  213 &   63 &  368 &   83 &  558 \\
   4 &    6 &   24 &   96 &   44 &  219 &   64 &  377 &   84 &  568 \\
   5 &    9 &   25 &  101 &   45 &  226 &   65 &  386 &   85 &  578 \\
   6 &   12 &   26 &  107 &   46 &  234 &   66 &  394 &   86 &  588 \\
   7 &   15 &   27 &  112 &   47 &  241 &   67 &  403 &   87 &  596 \\
   8 &   18 &   28 &  118 &   48 &  249 &   68 &  412 &   88 &  605 \\
   9 &   22 &   29 &  123 &   49 &  256 &   69 &  422 &   89 &  614 \\
  10 &   27 &   30 &  129 &   50 &  264 &   70 &  431 &   90 &  624 \\
\addlinespace[3pt]
  11 &   31 &   31 &  135 &   51 &  273 &   71 &  441 &   91 &  634 \\
  12 &   35 &   32 &  142 &   52 &  282 &   72 &  450 &   92 &  644 \\
  13 &   39 &   33 &  148 &   53 &  288 &   73 &  460 &   93 &  654 \\
  14 &   44 &   34 &  154 &   54 &  296 &   74 &  469 &   94 &  664 \\
  15 &   48 &   35 &  161 &   55 &  304 &   75 &  479 &   95 &  674 \\
  16 &   54 &   36 &  168 &   56 &  312 &   76 &  489 &   96 &  685 \\
  17 &   58 &   37 &  175 &   57 &  319 &   77 &  498 &   97 &  695 \\
  18 &   63 &   38 &  182 &   58 &  326 &   78 &  508 &   98 &  706 \\
  19 &   68 &   39 &  189 &   59 &  334 &   79 &  518 &   99 &  717 \\
  20 &   73 &   40 &  196 &   60 &  342 &   80 &  528 &  100 &  728 \\
\bottomrule
\end{tabularx}\par
\endgroup

\end{document}